\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,enumitem}
\usepackage[hscale=.8,top=18mm,bottom=20mm,footskip=11.5mm]{geometry}
\usepackage{xcolor}
\definecolor{refblue}{RGB}{25,58,111}
\usepackage[unicode,colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=refblue,
  pdftitle={Two bounds for the graph removal lemma}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathcal T}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\tw}{\operatorname{twr}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\step}[1]{\par\medskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=(\roman*),leftmargin=2.4em,topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[1]
\begin{document}

\begin{center}
{\LARGE\bfseries Two bounds for the graph removal lemma\par}
\bigskip
{\large Shengjie Xie\footnote{School of Mathematical Sciences, University
of Science and Technology of China, Hefei, Anhui, 230026, China.
Email: \href{mailto:jeff_776532@mail.ustc.edu.cn}{\texttt{jeff\_776532@mail.ustc.edu.cn}}.}
\qquad Tianming~Zhu\footnote{School of Mathematical Sciences, University
of Science and Technology of China, Hefei, Anhui, 230026, China.
Email: \href{mailto:zhutianming@mail.ustc.edu.cn}{\texttt{zhutianming@mail.ustc.edu.cn}}.}\par}
\end{center}

\begin{abstract}
Fox proved that a tower of twos of height $O_H(\log(1/\eps))$ suffices in the graph removal lemma. We show that two exponentials suffice whenever the core of $H$ is two-degenerate. For every graph $H$ of chromatic number at least four, we show that the order of the tower height in Fox's bound is best possible. In particular, this answers a question of O'Dowd for the four-clique. The first result follows from a rigidity bound for matchings and an entropy inequality for their endpoints. For the four-clique we decompose a quartic polynomial into functions of pairs of variables.
\end{abstract}

\section{Introduction}

Let $H$ be a graph on $h$ vertices with at least one edge. For a graph $G$, let $\T_H(G)$ be the set of subgraphs of $G$ isomorphic to $H$. We count each copy once and do not require it to be induced. In particular, $\T(G)=\T_{K_3}(G)$ is the set of unordered triangles in $G$. Counting injective edge-preserving maps instead multiplies $|\T_H(G)|$ by $|\Aut(H)|$.

For sufficiently small $\eps>0$, let $\delta_H(\eps)$ be the largest $\delta$ such that every $n$-vertex graph $G$ from which at least $\eps n^2$ edges must be deleted to destroy all copies of $H$ satisfies $|\T_H(G)|\ge\delta n^h$. We write $\delta(\eps)=\delta_{K_3}(\eps)$. Throughout, $\log$ denotes the logarithm to base two.

The graph removal lemma asserts that $\delta_H(\eps)>0$. The triangle case goes back to Ruzsa and Szemer\'edi~\cite{RS}. Erd\H{o}s, Frankl and R\"odl~\cite{EFR} showed that every $H$-free graph can be made $K_{\chi(H)}$-free by deleting $o(n^2)$ edges. The general removal lemma was stated by Alon, Duke, Lefmann, R\"odl and Yuster~\cite{ADLRY} and by F\"uredi~\cite{Furedi}. See Conlon and Fox~\cite[Section~1]{CFsurvey} for the history.

How fast can $1/\delta_H(\eps)$ grow as $\eps$ tends to zero? The proof using Szemer\'edi's regularity lemma~\cite{Sz} gives a tower of twos of height polynomial in $1/\eps$. The tower lower bounds of Gowers~\cite{Gowers} and Fox and Lov\'asz~\cite{FL} concern the number of parts required for regularity. For removal, Fox~\cite[Theorem~1]{Fox} reduced the height to $O_H(\log(1/\eps))$. Put $\tw(0)=1$, $\tw(t+1)=2^{\tw(t)}$ and $\log^* x=\min\{t\ge0:x\le\tw(t)\}$. Then Fox's bound is
\begin{equation}\label{eq:fox}
 \log^*(1/\delta_H(\eps))=O_H(\log(1/\eps)).
\end{equation}

We say that a tower of \emph{bounded height} suffices if one can bound $1/\delta_H(\eps)$ from above by starting with a polynomial in $1/\eps$ and applying $x\mapsto 2^x$ a fixed number of times. Both the polynomial and the number of iterations may depend on $H$.

Alon~\cite[Sections~2 and~3]{Alon} showed that a polynomial suffices precisely when $H$ is bipartite. For every nonbipartite $H$ his construction gives $1/\delta_H(\eps)\ge 2^{\Omega_H((\log(1/\eps))^2)}$. For the triangle, Ma and Xie~\cite[Theorem~1.1]{MX} proved that $1/\delta(\eps)\le 2^{2^{O(1/\eps)}}$. Does a tower of bounded height suffice for every fixed graph?

Building on Wang's work on induced removal~\cite{Wang}, O'Dowd~\cite[Theorem~1]{OD} answered this question in the negative. For the Wagner graph $W$, obtained from an eight-cycle by joining opposite vertices, the order of the height in \eqref{eq:fox} is necessary. Both $K_3$ and $W$ have chromatic number three. O'Dowd~\cite[Section~7]{OD} asked whether a tower of bounded height suffices for $K_4$.

We give two results on the dependence of the tower height on $H$. A graph is \emph{two-degenerate} if every nonempty subgraph has a vertex of degree at most two. A \emph{homomorphism} from $H$ to $F$ is a map from $V(H)$ to $V(F)$ taking edges to edges. A \emph{core} of $H$ is a subgraph of minimum order to which $H$ admits a homomorphism. A graph and its core have the same chromatic number, since a coloring of the core pulls back to a coloring of the graph.

\begin{theorem}\label{thm:upper}
Let $H$ be a graph on $h$ vertices whose core is two-degenerate. There is a constant $C_h>0$ such that the following holds for all sufficiently small $\eps>0$. Let $G$ be an $n$-vertex graph. If at least $\eps n^2$ edges must be deleted from $G$ to destroy all copies of $H$, then
\begin{equation}\label{eq:upper}
 |\T_H(G)|\ge 2^{-2^{(2/\eps)^{C_h}}}n^h .
\end{equation}
\end{theorem}

In particular, \eqref{eq:upper} holds for every two-degenerate graph. Such graphs are three-colorable by a greedy coloring in reverse deletion order. The bound also holds for every three-colorable graph containing a triangle, since a three-coloring gives a homomorphism onto that triangle and hence the core is $K_3$.

\begin{theorem}\label{thm:main}
Let $H$ be a graph with $\chi(H)\ge4$. Then
\begin{equation}\label{eq:general}
 \log^*(1/\delta_H(\eps))=\Theta_H(\log(1/\eps)).
\end{equation}
\end{theorem}

In particular, no tower of bounded height suffices for $K_4$. The two theorems give a dichotomy for graphs containing a triangle. If $H$ is three-colorable, two exponentials suffice. Otherwise the order of the tower height in \eqref{eq:fox} is best possible.

O'Dowd~\cite[Section~7]{OD} observed that the triangle bound of Ma and Xie transfers to graphs with core $K_3$. For graphs with an odd cycle as core he sketched a double-exponential bound, citing the companion manuscript \emph{A double-exponential removal bound for cycles}. For the lower bound, he treated graphs whose core contains an induced copy of $W$ and outlined the argument for triangle-free, three-connected cores. The general case of three-chromatic graphs with triangle-free cores remains open.

\paragraph{The $(6,3)$-problem.}
The triangle removal lemma arose from a question of Brown, Erd\H{o}s and S\'os~\cite{BES}. Let $f_3(n,6,3)$ be the maximum number of triples on $n$ vertices such that any three distinct triples span at least seven vertices. Ruzsa and Szemer\'edi~\cite{RS} proved that $f_3(n,6,3)=o(n^2)$. Their construction using Behrend's progression-free sets~\cite{Behrend} gives $f_3(n,6,3)\ge n^2 2^{-O(\sqrt{\log n})}$. Green's construction of corner-free sets~\cite{Green} improves the constant in the exponent. Hunter~\cite[Theorems~1 and~2]{Hunter} obtained a further improvement and deduced a stronger lower bound for $1/\delta(\eps)$.

To see how triangle removal gives an upper bound, consider such a system of triples. If two triples share a pair, no third triple meets their union of four vertices. Thus, by discarding at most $n/4$ triples, we may suppose that any two triples meet in at most one vertex. Replace each of the remaining $m$ triples by a triangle on its vertices. These triangles are edge-disjoint. Any further triangle would use edges from three distinct triples spanning at most six vertices. Hence the graph has exactly $m$ triangles, and exactly $m$ edge deletions are needed to destroy them. Writing $\rho=m/n^2$ and assuming $m>0$, we obtain, for some absolute $C$,
\[
  2^{-2^{C/\rho}}\le \delta(\rho)\le \frac{m}{n^3}=\frac{\rho}{n}.
\]
Taking logarithms twice gives $f_3(n,6,3)=O(n^2/\log\log n)$, as in Ma and Xie~\cite[Corollary~1.3]{MX}. Here it matters that their inner exponent is linear in $1/\rho$. The bound in \eqref{eq:upper} allows a power of $1/\rho$.

Conversely, if all triangles of a graph are edge-disjoint, any three of them span at least seven vertices. Otherwise their three pairwise intersections would be distinct vertices forming a fourth triangle. Thus the maximum number of triangles in such a graph differs from $f_3(n,6,3)$ by at most $n/4$.

The more general problem of Brown, Erd\H{o}s and S\'os asks for $k$ triples spanning at most $k+3$ vertices in every sufficiently large triple system with $\Omega(n^2)$ triples, for each fixed $k\ge3$. Conlon, Gishboliner, Levanzov and Shapira~\cite[Theorem~1]{CGLS} obtained $k+O(\log k/\log\log k)$ in place of $k+3$.

An equivalent form of the $(6,3)$-theorem says that an $n$-vertex graph whose edges can be partitioned into at most $n$ induced matchings has $o(n^2)$ edges~\cite[Section~1]{CFsurvey}. A matching is induced if its endpoints span no other edges. When $4$ divides $n$ and each matching has size $n/4$, Fox, Huang and Sudakov~\cite[Theorem~1.3]{FHS} gave a logarithmic upper bound on the number of matchings. Jin, Xiao, Li and Xiao~\cite[Theorem~1.1]{JXLX} sharpened it to $2\log n+2$.

\paragraph{Related removal problems.}
Suppose the host graph has minimum degree at least $\gamma n$. Fox and Wigderson~\cite[Theorems~1.2 and~1.3]{FW} proved a linear triangle removal bound for fixed $\gamma>1/3$ and ruled out polynomial bounds for $\gamma<1/3$. For $C_{2k+1}$, Gishboliner, Jin and Sudakov~\cite[Theorem~1.2]{GJS} found the threshold for a polynomial bound to be $1/(2k+1)$.

In asymmetric removal one counts copies of a graph $F$ in a host from which at least $\eps n^2$ edges must be deleted to destroy all copies of $H$. For $H=K_3$ and $F=C_5$, Csaba~\cite[Theorem~5.2]{Csaba} obtained a single-exponential bound in the tripartite case. Gishboliner, Shapira and Wigderson~\cite[Theorem~1.3]{GSW} proved that for arbitrary hosts there are at least $c\eps^{10}n^5$ five-cycles for an absolute $c>0$ and sufficiently large $n$. Noel~\cite{Noel} has proposed a triangle-free tripartite graph $F$ for which no polynomial bound holds when $H=K_3$.

For $H=K_t$ with $t\ge4$, Gir\~ao, Hurley, Illingworth and Michel~\cite[Theorem~1.1]{GHIM} showed that one can choose a $t$-chromatic graph $F$ for which a polynomial bound holds. Taking $F=K_t$ requires a tower of logarithmic height by Theorem~\ref{thm:main}.

In the induced removal lemma of Alon, Fischer, Krivelevich and Szegedy~\cite{AFKS}, one counts induced copies and allows both edge additions and edge deletions. Conlon and Fox~\cite[Theorem~1.3]{CFreg} obtained a tower bound. Wang~\cite[Theorem~1]{Wang} proved that, for each fixed $\Delta\ge2$, the height has order $1/\eps$ for every sufficiently large connected triangle-free graph of maximum degree at most $\Delta$. Thus for a sufficiently long cycle the induced problem requires unbounded tower height, while two exponentials suffice for ordinary removal. For the induced four-cycle, the exponential bound of Gishboliner and Shapira~\cite{GS} was recently improved to a polynomial bound by Lu, Fan and Zhou~\cite[Theorem~1.1]{LFZ}.

The hypergraph removal bound of Hou and Zhao~\cite[Theorem~1.1]{HZ} depends on the length of a longest strict chain of nonempty intersections of edges. A graph admits at most two members in such a chain, an edge and a vertex, giving the logarithmic height in \eqref{eq:fox}.

\paragraph{Outline of the proofs.}
Both proofs use distributions on copies for which each prescribed edge has small probability. For the upper bound we obtain such a distribution from a packing of edge-disjoint copies. For the lower bound we construct a distribution explicitly. The restriction on its edge probabilities then gives a lower bound on the number of edges meeting every copy.

Deleting a vertex of degree two leaves two neighbors which need not be adjacent. The packing controls their separate distributions conditional on the deleted vertex. It need not give a useful bound on their joint distribution. The matching rigidity lemma of Ma and Xie~\cite[Lemma~7.1]{MX} suggests how to control this loss. We use arithmetic tensor geometry~\cite{Arithmetic} to prove a rank bound for matrices whose rows are partitioned into matchings. From this we deduce an inequality for the sum of the two marginal entropies. We apply the inequality at several scales, keeping the projected copies in unions of Cartesian products. The dependence on the number of products is important even when the original counting problem has no such restrictions.

O'Dowd~\cite[Section~7]{OD} exhibited an obstruction to extending the local estimate of Ma and Xie~\cite[Lemma~6.3]{MX} from two neighbors to three. For the lower bound we choose in the core of $H$ an induced subgraph $J$ of minimum order which is not three-colorable. It is three-edge-connected and remains connected on deleting the ends of any edge. We use the recursive construction of O'Dowd~\cite{OD}, in which one replaces a Boolean circuit by tests on vertices and edges and a much smaller circuit. Each replacement must preserve the bounds on edge probabilities. If $J$ has at least five vertices, we check multiplication by interpolation at five points. To implement the resulting linear equations in the presence of separating pairs we use a flow on an incidence graph.

If $J=K_4$, we have only four positions, and every pair is an edge. We use two interpolations to ensure that one incorrect square gives many incorrect squares in a longer list. A lift from modulus $Q$ to modulus $Q^2$ then gives a quartic with bounded carries. The main algebraic step is to write the quartic as a sum of functions of pairs together with terms of smaller degree whose coefficients depend on the carries.

We prove Theorem~\ref{thm:upper} in Section~\ref{sec:counting}. In Section~\ref{sec:iteration} we give the reductions for Theorem~\ref{thm:main}. Section~\ref{sec:four} treats the four-clique, and Section~\ref{sec:extension} treats the remaining graphs.

\section{The upper bound for two-degenerate graphs}\label{sec:counting}

We use a partite version of the problem. Write $[m]=\{1,\ldots,m\}$ and $a\ll b$ if $a=O(b)$. For two sets $X,Y$ we write $XY=X\times Y$ and $xy=(x,y)$. For each vertex $v$ of the pattern graph let $X_v$ be a separate set of size $n$. For each edge $uv$ specify the allowed pairs in $X_u X_v$. A \emph{copy} is a tuple in $\prod_v X_v$ satisfying these restrictions. A \emph{packing of mass $d$} is a nonnegative measure on copies, of total mass $d$, whose projection assigns at most $1/n$ to each value at a vertex and at most $1/n^2$ to each pair on an edge. A \emph{box} is a product $\prod_v B_v$ with $B_v\subseteq X_v$. Densities in this setting are probabilities under independent uniform choices in the parts.

For the proof of \eqref{eq:upper} it suffices to count copies in the whole product. We shall prove the stronger bound in Proposition~\ref{prop:boxes} for a union of boxes. We first establish the rank and entropy inequalities used in its proof.

\subsection{A rank bound for matchings}

We use the following consequence of arithmetic tensor geometry. Place a finite set $S$ of sites in the plane. A wire of dimension $q$ between $a,b$ supplies the tensor $\sum_{i=1}^q e_i^a\otimes e_i^b$ and costs $|a-b|\log q$. A network takes their tensor product and applies a linear map to the factors at each site, with one-dimensional outputs allowed at auxiliary sites. Its cost is the sum of the costs of the wires. For $U\subseteq S$ nonempty let
\[
 D_U(q)=\sum_{i=1}^q\bigotimes_{a\in U}e_i^a .
\]
Write $W(U)$ for half the perimeter of the convex hull, with a segment contributing its length and a singleton zero.

Suppose a sum of $l$ networks over $\F_2$, each of cost at most $D$, produces $\bigotimes_i D_{U_i}(q_i)$. Then
\begin{equation}\label{eq:wire}
 \sum_i W(U_i)\log q_i\le D+W(S)\log l.
\end{equation}
This follows from~\cite[Theorems 5.8 and 8.1]{Arithmetic}. Indeed lift the local matrices to integer matrices, contract over the reals and add. The resulting integral tensor reduces to the indicated product modulo two. The two theorems give the left side as a lower bound for its supremal spectral value $\mathcal P_2$. Each ordinary logarithmic spectral value in the supremum is bounded above by the right side. Products add values, local linear maps cannot increase them, and the value of a sum is at most the largest value plus $W(S)\log l$. The last property follows by taking the direct sum and then applying local maps, since exponentiating the value to base two after division by $W(S)>0$ gives an additive functional on direct sums. We only need \eqref{eq:wire} with $W(S)>0$.

We apply \eqref{eq:wire} with four output sites. The rows assigned to a column form a matching, so either endpoint and the column determine the other endpoint. The exceptional entries can be handled separately because, within each column, only a small set of endpoints is needed to cover them.

\begin{lemma}\label{lem:matchrank}
Let the rows of a binary matrix with $m$ columns be partitioned into $m$ classes of size $N\ge1$, one assigned to each column. Each row $u$ has endpoints $(y_u,z_u)$, forming a bipartite matching within the rows assigned to any one column. For $s\in[m]$, let $M_s$ be the indicator of the rows assigned to $s$ and $V_s$ the $s$th column. Suppose $V_s$ is one on the rows assigned to $s$ and there are endpoint sets $I_s,J_s$ such that
\[
 \operatorname{supp}(V_s-M_s)\subseteq\{u:y_u\in I_s\text{ or }z_u\in J_s\},
 \qquad |I_s|,|J_s|\le N2^{-b}.
\]
If $\log m\ge2b$ and $b$ is sufficiently large, then
\[
 \log r_*\ge c\sqrt{b\log m},\qquad r_*=\dim_{\F_2}\operatorname{span}\{V_s:s\in[m]\},
\]
where $c>0$ is an absolute constant.
\end{lemma}
\begin{proof}
Let $k=\max(1,\lfloor N2^{-b/2}\rfloor)$ and $\eta=2^{-b/8}$. Map the two endpoint sets to $[k]$ independently by uniform random functions. In each matching the $N$ images are independent uniform pairs. For $k>1$, the probability that there is no matching of size at least $(1-\eta)k$ among them is at most
\[
 4^k\exp(-N\eta^2)<1/2,
\]
since a maximal matching of smaller size leaves an empty rectangle with both sides of size at least $\eta k$. For $k=1$ success is automatic.

Fix maps for which at least half the columns succeed. Keep $m'\ge m/2$ successful columns of the matrix with columns $V_s$, taking only the matching rows just found for each. Complete these matchings to perfect matchings by inserting zero rows. Let $C$ denote the resulting matrix and $\alpha_u,\beta_u\in[k]$ the new endpoints. For each column take the images of its exceptional sets and add the left endpoints of the inserted rows assigned to it. Each set has size at most $k2^{-b/10}$, since for $N\ge2^{b/2}$ we have $N2^{-b}\le2^{1-b/2}k$ and otherwise the sets are empty. Denote by $D$ the matrix with a one in each row precisely at its assigned column $j(u)$. The matrices $C,D$ now differ only on the exceptional entries.

Put $L=\log m'$, $h=\sqrt{b/(100L)}$ and let
\[
 A=(-1,0),\qquad O=(0,0),\qquad E=(1,0),\qquad V=(1,h).
\]
To a matrix $P$ associate
\[
 T(P)=\sum_{u,s}P_{us}\,e^A_{(\alpha_u,s)}\otimes e^O_u
                    \otimes e^E_{\beta_u}\otimes e^V_s .
\]
At $A$ permute $(\alpha_u,j(u))$ to $(\beta_u,j(u))$ and at $O$ relabel $u$ by $(\beta_u,j(u))$. Thus $T(D)$ becomes $D_{\{A,O,E\}}(k)\otimes D_{\{A,O,V\}}(m')$. With $D_0=2\log k+\sqrt{4+h^2}\,L$, the left side of \eqref{eq:wire} for this product equals
\[
 D_0+\frac{1+\sqrt{1+h^2}-\sqrt{4+h^2}}2 L
 \ge D_0+h^2L/10 ,
\]
where the inequality follows by rationalizing the two differences from $1$ and $2$, respectively, using $0<h<1/4$.

We produce $T(D)$ by three networks.
\begin{enumerate}
\item Since $\operatorname{rank} C\le r_*$, factor $C_{us}=\sum_{i=1}^{r_*} a_{ui}b_{is}$. Join $O$ to the midpoint of $AV$ by a wire of dimension $r_*$. At $O$ use $a_{ui}$ to output $u$ and send $\alpha_u,\beta_u$ to $A,E$, respectively. At the midpoint use $b_{is}$ to send $s$ to $A,V$. This produces $T(C)$ at cost $D_0+(h/2)\log r_*$.
\item Assign each discrepancy to one of the two endpoints witnessing it. For the left discrepancies send the allowed pairs $(\alpha,s)$ from $A$ to $O$, and send $\beta,s$ from $E,V$ to $O$. There are at most $km'2^{-b/10}$ allowed pairs. The cost is at most
\[
 2\log k+(1+\sqrt{1+h^2})L-b/10\le D_0 .
\]
\item For the right discrepancies send $\beta,s$ from $E,V$ to the midpoint of $OE$ and forward only the allowed pairs to $O$. Send all $(\alpha,s)$ from $A$ to $O$. This costs at most
\[
 2\log k+(3/2+\sqrt{1/4+h^2})L-b/20\le D_0 .
\]
\end{enumerate}
In the last two networks the map at $O$ checks that the two copies of $s$ agree and outputs the sum of the basis vectors $e_u^O$ for the rows with the specified endpoints and the assigned discrepancy. Omit empty networks. The auxiliary sites are in the convex hull and $W(S)<4$. Applying \eqref{eq:wire} after the permutations gives
\[
 b/1000\le (h/2)\log r_*+4\log 3 ,
\]
which proves the assertion.
\end{proof}

\subsection{Entropy of the two endpoints}

Let $\mathcal U$ be a finite set of rows with endpoints $y_u,z_u\in\Omega$ and an involution interchanging the endpoints. A set or function on $\mathcal U$ is \emph{symmetric} if it is invariant under this involution. For a symmetric function $g:\mathcal U\to\mathbb R$ and a nonempty symmetric set $D\subseteq\mathcal U$, put
\[
 \Phi_g(D)=\max_{\pi}\left(\frac{H_\pi(y)+H_\pi(z)}2+\E_\pi g\right),
\]
where $\pi$ ranges over probability distributions on $D$ and $H$ denotes Shannon entropy in bits. In the induction $g(u)$ will be proportional to the number of scales at which the row $u$ has few extensions.

By concavity there is a symmetric maximizer with a common endpoint law $p$. Every endpoint in $D$ has positive probability, since otherwise mixing in a small proportion of a row containing it and its reverse gives an infinite positive directional derivative. Taking the derivative towards each row gives
\begin{equation}\label{eq:variation}
 -\tfrac12\log(p(y_u)p(z_u))+g(u)\le\Phi_g(D)\qquad(u\in D).
\end{equation}
If $D'$ is obtained by deleting the rows meeting $I\subseteq\Omega$ and is nonempty, then
\begin{equation}\label{eq:drop}
 \Phi_g(D)-\Phi_g(D')\ge-\log(1-p(I)).
\end{equation}
Indeed, averaging \eqref{eq:variation} over a symmetric maximizer on $D'$ with endpoint law $p'$ gives the lower bound $D_{\rm KL}(p'\Vert p)$ for the difference. Conditioning $p$ outside $I$ gives \eqref{eq:drop}.

\begin{lemma}\label{lem:entropy}
Let $\mathcal A\subseteq\mathcal U$ and $g:\mathcal U\to\mathbb R$ be symmetric. Let $F$ be a zero-one matrix on $\mathcal U\times X$ with symmetric columns $F_x$ and put $r=\dim_{\F_2}\operatorname{span}\{F_x:x\in X\}$. Let $P$ be a zero-one matrix on $\Omega\times X$ whose zero set is a union of at most $m$ rectangles, that is, products of a set of rows and a set of columns. For each $x\in X$ let
\[
 D_x=\{u:F_x(u)P(y_u,x)P(z_u,x)=1\}.
\]
Suppose $D_x$ is nonempty and a symmetric maximizer $\pi_x$ for $\Phi_g(D_x)$ has endpoint law $p_x$ satisfying $H(p_x)\ge\log|\Omega|-B$, where $B\ge1$. Suppose also that $\pi_x(\mathcal A)\ge\eta>0$. Delete the rows meeting a set $I_x$ with $p_x(I_x)\le\eta/100$ to obtain $D'_x$. If each $u\in\mathcal A$ belongs to $D'_x$ for at most a $2^{-K}$ fraction of the columns, then
\[
 K\ll\eta^{-2}(1+\log r+B\log(2+m))^2 .
\]
\end{lemma}

\begin{proof}
We may assume $\eta K\ge32$. Write $\xi=\eta/100$ and let $\bar h,\bar g$ be the respective averages of $H(p_x),\E_{\pi_x}g$ over $X$. Take a uniform word $\boldsymbol x\in X^t$ and, given $\boldsymbol x$, choose the rows $u_i$ independently with laws $\pi_{x_i}$. Write $\boldsymbol y,\boldsymbol z$ for the two endpoint words and $p_{\boldsymbol x}$ for their common conditional law. By the law of large numbers, with probability tending to one as $t\to\infty$,
\begin{align*}
 \sum_i\Phi_g(D_{x_i})&\le t(\bar h+\bar g+\xi),&
 \sum_i g(u_i)&\ge t(\bar g-\xi),\\
 \max\{p_{\boldsymbol x}(\boldsymbol y),p_{\boldsymbol x}(\boldsymbol z)\}
 &\le 2^{-t(\bar h-\xi)},&
 |\{i:u_i\in\mathcal A\}|&\ge\eta t/2.
\end{align*}
Here the negative logarithm of each endpoint probability has expectation $t\bar h$.

For large $t$, at least half the columns $\boldsymbol x$ have conditional probability at least $1/2$ of satisfying these inequalities. Using two separate copies of $\Omega^t$, in each such column take a maximal bipartite matching of successful row words in the conditional support. Its endpoints cover probability at least $1/2$, so we can trim all matchings to the same size $N\ge 2^{t(\bar h-\xi)}/4$.

Choose $s=\lfloor 2^{t\eta K/16}\rfloor$ independent uniform columns from this set. For a fixed row word and a fresh such column $\boldsymbol w$, the probability that $u_i\in\mathcal A\cap D'_{w_i}$ on at least $\eta t/4$ coordinates is at most $2^{1+t-K\eta t/4}$, by a union bound and conditioning. Delete each matching row for which this happens in any other chosen column. The expected proportion deleted is $o(1)$. Thus we can keep at least $s/2$ columns with at least $N/2$ rows each, trimming to equal sizes.

Restrict $F^{\otimes t}$ to these rows and columns and first multiply its entries by the two products of the $P$ tests. The assigned entries are one. At any other nonzero entry in column $\boldsymbol w$, all $u_i$ lie in $D_{w_i}$, and at least $\eta t/4$ coordinates have an endpoint in $I_{w_i}$. Put
\[
 \widehat p_x(a)=p_x(a)2^{\one_{I_x}(a)}/(1+p_x(I_x)).
\]
Applying \eqref{eq:variation} at $\boldsymbol w$ and using the bound on $\sum_i g(u_i)$ from the assigned column gives
\[
 \widehat p_{\boldsymbol w}(\boldsymbol y)\widehat p_{\boldsymbol w}(\boldsymbol z)
 \ge 2^{-2t(\bar h+2\xi)+\eta t/4}(1+\xi)^{-2t}
 \ge 2^{-2t(\bar h-\eta/16)} .
\]
Thus one endpoint belongs to the set of words of probability at least $2^{-t(\bar h-\eta/16)}$ under this product law. There are at most $2^{t(\bar h-\eta/16)}$ such words.

It remains to approximate the product of the $P$ tests at each endpoint. Its zero set is a union of at most $tm$ rectangles with indicators $f_j(\boldsymbol y)g_j(\boldsymbol w)$. Over $\F_2$ take the product of $\ell=\lceil3Bt\rceil$ independent copies of
\[
 1+\sum_j \zeta_j f_j(\boldsymbol y)g_j(\boldsymbol w),
\]
with independent fair bits $\zeta_j$. The product is one at every passing entry and errs with probability $2^{-\ell}$ elsewhere. Its rank is at most $\binom{tm+\ell}{\ell}$ by expansion into monomials. Use the same approximation at both endpoints. By averaging, we can fix the bits so that at least half the remaining columns have at most $4|\Omega|^t2^{-\ell}$ erroneous endpoint words each. Keep these columns and their rows, adding the erroneous words to the exceptional sets.

Since $\bar h\ge\log|\Omega|-B$, each exceptional set has size at most $(N/2)2^{-t\eta/32}$ for large $t$. By Lemma~\ref{lem:matchrank} with $b=\lfloor t\eta/32\rfloor$, the logarithm of the resulting rank is $\Omega(t\eta\sqrt K)$. On the other hand, multiplying rank decompositions bounds it above by
\[
 t\log r+2\log\binom{tm+\ell}{\ell}\le t\log r+O(Bt\log(2+m)).
\]
The conclusion follows.
\end{proof}

\subsection{Counting copies at several scales}

Fix a two-degenerate graph $H$ on $h$ vertices. Unions of boxes arise naturally in the induction. Once we fix the value of a deleted vertex, the restrictions on its neighbors are separate, but different choices give different boxes. We apply induction to several unions at once so that the packing loses only a constant factor at each deletion.

\begin{proposition}\label{prop:boxes}
Suppose a packing of mass $d>0$ is supported on copies of $H$ in a union of $K\ge1$ boxes. If $q$ is the probability of a copy in this union, then for a constant $C_h$ depending only on $h$,
\[
 \log(1/q)<(2+\log K)^{(2/d)^{C_h}}.
\]
\end{proposition}

\begin{proof}
Let $D=\log(2/d)$, $a_h=16^h$ and $0<\alpha\le1$. We prove the following assertion for positive integers $J,L_1,\ldots,L_J$ satisfying
\begin{equation}\label{eq:scales}
 L_1\ge C(D+J+1)/\alpha,\qquad L_{i+1}\ge L_i^{a_h},
\end{equation}
where $C$ is a sufficiently large absolute constant. For each $i$ let $\mathcal R_i$ be a union of at most $2^{L_i}$ boxes with copy probability $q_i\le 2^{-L_i^{a_h}}$. If every copy of positive packing weight lies in at least $\alpha J$ of these unions, then
\begin{equation}\label{eq:scalenumber}
 J<c_h\alpha^{-2}D.
\end{equation}
Choose $c_1=2^{16}$ and $c_h=64c_{h-1}$ for $h\ge2$.

For $h=1$ the hypotheses are impossible, since the vertex capacity gives $d\le\sum_i q_i<d$. Assume $h\ge2$ and $J\ge c_h\alpha^{-2}D$. Delete a vertex $x$ of degree at most two and put $H'=H-x$. For every packed copy and each $i$ at which it lies in $\mathcal R_i$, choose a box witnessing this fact. We call $i$ a chosen level of the copy. The projection of any part of the packing onto $H'$ still satisfies all capacities.

If $x$ has just one neighbor $y$, restrict the $y$-factor of each box at level $i$ to values having at least $2^{-2L_i}n$ neighbors in its $x$-factor. If $x$ is isolated, discard boxes whose $x$-factor has size less than $2^{-2L_i}n$. In either case discard packed copies losing any chosen box. By the edge or vertex capacity the loss per box is at most $2^{-2L_i}$, so the total loss is at most $\sum_i2^{-L_i}<d/2$. On dropping the $x$-factor, the new copy probabilities are at most $2^{2L_i}q_i\le 2^{-(L_i^2)^{a_{h-1}}}$, by counting extensions. Induction with mass $d/2$, proportion $\alpha$ and scales $L_i^2$ gives a contradiction.

\step{Replacing the two incident edge relations}
Suppose the deleted vertex has two neighbors. Write $X,Y,Z$ for its class and the two neighboring classes, respectively. We use $x,y,z$ for the values in these three classes. Let $A(x,y),B(x,z)$ be the edge indicators on $XY,XZ$. Write $\boldsymbol v$ for an assignment on $H'$ and $R_i(\boldsymbol v,x)$ for the indicator that $\boldsymbol v$ is a copy of $H'$ and its extension by $x$ belongs to $\mathcal R_i$. Fix a level and write $L=L_i$, $T=L^{a_h/2}$. We claim that there are zero-one matrices $A'_i(x,y),B'_i(x,z)$, each vanishing on a union of at most $2^{5T}$ rectangles and equal to one elsewhere, with
\begin{equation}\label{eq:replacement}
 \Pr(A=1,A'_i=0)+\Pr(B=1,B'_i=0)+\E R_i A'_i B'_i\le 2^{-T}.
\end{equation}

Take $2^{4T}$ independent uniform samples of all variables of $\boldsymbol v$ except $y$. Put $A'_i(x,y)=0$ if some sample gives $R_i B=1$, and put $A'_i=1$ otherwise. Each sample excludes at most $2^L$ rectangles, since the remaining edge conditions on $H'$ restrict only $y$. The expected loss from $A$ is at most $2^{4T}q_i$, and $\E R_i A'_i B\le 2^{-4T}$, including the sampling. Indeed, if a sample excludes $(x,y)$ with probability $t$, use $t(1-t)^m\le 1/m$ with $m=2^{4T}$. Next sample all variables of $\boldsymbol v$ except $z$ in the same way, using $R_i A'_i$ and $2^{2T}$ samples to define $B'_i$. The expected loss from $B$ is at most $2^{-2T}$, and the same holds for $\E R_i A'_i B'_i$. Averaging proves \eqref{eq:replacement}.

\step{Copies with many extensions}
At a chosen level $i$, let $X_i$ be the $X$-factor of the witnessing box. Call the level frequent for this copy if
\begin{equation}\label{eq:frequent}
 \Pr_{x'}(x'\in X_i,\ A'_i(x',y)B'_i(x',z)=1)\ge 2^{-L_i^5}
\end{equation}
for a uniform $x'$, and rare otherwise. Suppose copies with at least $\alpha J/2$ frequent levels have mass at least $d/4$. At each level take $m_i=8\cdot 2^{L_i^5}$ independent uniform samples $x'$. For each sample project the boxes containing $x'$ in their $X$-factor and restrict $y,z$ by the two tests in \eqref{eq:frequent}. This gives at most $m_i2^{L_i}\le2^{L_i^6}$ boxes. Their expected copy probability is at most $m_i2^{-L_i^{a_h/2}}$ by \eqref{eq:replacement}, taking the union over boxes before summing over samples. By Markov's inequality, with probability at least $3/4$ all new probabilities are at most $2^{-(L_i^6)^{a_{h-1}}}$.

Each frequent level misses its projected copy with probability at most $e^{-8}$. Thus the expected fraction of the selected mass losing more than half its frequent levels is at most $2e^{-8}$. We may meet all the density bounds and still project mass at least $d/8$ belonging to at least $\alpha J/4$ new unions per copy. Induction with $d/8,\alpha/4,L_i^6$ now gives a contradiction. Indeed \eqref{eq:scales} holds for these parameters, and $16c_{h-1}(D+3)\le c_hD$. Here and above we may scale down a packing to the indicated mass.

\step{Copies with few extensions}
We are left with mass at least $3d/4$ on copies having at least $\alpha J/2$ rare levels. Discard those failing either new test at their actual values at any level. By \eqref{eq:replacement} and the two edge capacities the loss is at most $\sum_i2^{-L_i^{a_h/2}}<d/4$.

Make a row $u$ for each remaining copy, recording its rare levels and their sets $X_i(u)$. Take its endpoints $y,z$ in $\Omega=Y\sqcup Z$ and add the reversed row. Let $e_i(u)$ indicate rarity at level $i$, and define
\[
 F_i(u,x)=
 \begin{cases}
  \one_{X_i(u)}(x)&\text{if }e_i(u)=1,\\
  1&\text{otherwise}.
 \end{cases}
\]
Define $P_i(y,x)=A'_i(x,y)$ for $y\in Y$ and $P_i(z,x)=B'_i(x,z)$ for $z\in Z$. Starting with all rows $D_{0,x}$, form
\[
 \widetilde D_{i,x}=\{u\in D_{i-1,x}:F_i(u,x)=1\},\qquad
 D_{i,x}=\{u\in\widetilde D_{i,x}:P_i(y_u,x)P_i(z_u,x)=1\}.
\]
Both rows of a copy belong to $D_{J,x}$ for its own value of $x$.

At least $dn/4$ columns carry mass at least $d/(4n)$, since each carries at most $1/n$. For any such column the normalized packing, split equally between the two orientations, has endpoint atoms at most $2/(dn)$ by the two edge capacities. Put $\lambda=\alpha/1024$ and $g_i(u)=\lambda\sum_{j\le i}e_j(u)$. Since $g_J(u)\ge\lambda\alpha J/2$ for every row,
\[
 \Phi_{g_J}(D_{J,x})-\Phi_0(D_{0,x})
 \ge \lambda\alpha J/2-\log(4/d)>\lambda\alpha J/4.
\]
For some $i$ the increase from $i-1$ to $i$ exceeds $\lambda\alpha/4$. Let $\pi_x$ attain $\Phi_{g_i}(\widetilde D_{i,x})$ with common endpoint law $p_x$. Then
\[
 \Phi_{g_i}(D_{i,x})\le \Phi_{g_i}(\widetilde D_{i,x})
 \le \Phi_{g_{i-1}}(D_{i-1,x})+\lambda\pi_x(e_i=1).
\]
Consequently $\pi_x(e_i=1)>\alpha/4$, and the loss in the first inequality is at most $\lambda$. By \eqref{eq:drop} the excluded endpoints have $p_x$-probability at most $1-2^{-\lambda}\le\lambda$. Also $H(p_x)\ge\log(2n)-B$ with $B=D+1+\lambda J$, by comparison with the normalized packing on $D_{J,x}$.

Fix $i$ chosen by at least $dn/(4J)$ columns. For each such $x$ let $I_x=\{a:P_i(a,x)=0\}$. We have $p_x(I_x)\le\lambda<(\alpha/4)/100$. On these columns apply Lemma~\ref{lem:entropy} with $\mathcal A=\{u:e_i(u)=1\}$, $\eta=\alpha/4$, $g=g_i$, $F=\prod_{j\le i}F_j$ and $P=\prod_{j<i}P_j$, with products taken entrywise. The two row sets in the lemma are precisely $\widetilde D_{i,x}$ and $D_{i,x}$. Each $F_j$ has at most $1+2^{L_j}$ distinct rows, so $\log\operatorname{rank}F\le3L_i$. The zero set of $P$ is a union of at most $\sum_{j<i}2^{1+5L_j^{a_h/2}}\le2^{8L_i}$ rectangles. Each row in $\mathcal A$ survives in at most a fraction $(4J/d)2^{-L_i^5}\le2^{-L_i^5/2}$ of the chosen columns since \eqref{eq:frequent} fails. The lemma gives
\[
 L_i^5/2=O\big(\alpha^{-2}(D+J+1)^2L_i^2\big),
\]
contrary to \eqref{eq:scales}. This proves \eqref{eq:scalenumber}.

Finally take $\alpha=1$, $J=\lceil c_hD\rceil$ and the given union at every level. Choose $L_1$ the least integer satisfying \eqref{eq:scales} and $L_1\ge\log K$, and take $L_{i+1}=L_i^{a_h}$. By \eqref{eq:scalenumber},
\[
 \log(1/q)< L_1^{a_h^J}\le(2+\log K)^{(2/d)^{C_h}},
\]
where the last inequality follows from $L_1\le\log K+O_h(D+1)$ and $J=O_h(D)$.
\end{proof}

\subsection{From partite copies to ordinary copies}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Let $F$ be a core of $H$, with $f$ vertices and $m$ edges. Every endomorphism of $F$ is an automorphism, since otherwise its image would contradict minimality. Thus a homomorphism from $H$ to $F$ can be composed with an automorphism of $F$ to give a retraction. In particular $F$ is induced, since every edge of $H$ on its vertices is fixed by this retraction. Also $F$ has no isolated vertices.

Let $G$ be an $n$-vertex graph from which at least $\eps n^2$ edges must be deleted to destroy all copies of $H$. Since $F\subseteq H$, destroying every $F$ destroys every $H$. A maximal family of edge-disjoint copies of $F$ has size at least $\eps n^2/m$. Take a separate copy of $V(G)$ for each vertex of $F$, and allow pairs corresponding to edges of $G$. Choose one labeling of each member of the family and give the resulting tuple weight $1/n^2$. The edge conditions for a packing hold by construction. The vertex conditions follow by summing over any incident edge. Applying Proposition~\ref{prop:boxes} with $K=1$ gives
\[
 t(F,G):=\frac{\operatorname{hom}(F,G)}{n^f}\ge 2^{-2^{(2m/\eps)^{C_f}}},
\]
where $\operatorname{hom}$ counts all homomorphisms.

If a vertex is replaced by $a$ independent twins, the homomorphism density of the new graph is at least the $a$th power of the old density. Indeed, for fixed images of the other vertices let $p$ be the extension probability, taking $p=0$ if an edge among those vertices fails. The two densities are $\E p^a$ and $\E p$, respectively. The fibers of the retraction have sizes $a_1,\ldots,a_f$, and $H$ is a spanning subgraph of the corresponding blow-up of $F$. Thus
\[
 t(H,G)\ge t(F,G)^{a_1\cdots a_f}=:\eta .
\]
Each copy of $H$ gives exactly $|\Aut(H)|$ injective homomorphisms. Since the proportion of maps with a repeated value is at most $\binom h2/n$, we have
\[
 |\Aut(H)|\,|\T_H(G)|\ge\big(t(H,G)-\tbinom h2/n\big)n^h .
\]
If $n\ge h^2/\eta$, then $|\T_H(G)|/n^h\ge\eta/(2|\Aut(H)|)$. Otherwise $G$ contains at least one copy of $H$, so $|\T_H(G)|/n^h\ge n^{-h}>(\eta/h^2)^h$. Both bounds imply \eqref{eq:upper} on increasing $C_h$.
\end{proof}

\section{The lower bound for graphs of chromatic number at least four}\label{sec:iteration}

By \eqref{eq:fox}, it remains to prove the lower bound in \eqref{eq:general}. Let $\chi(H)\ge4$ and let $F$ be a core of $H$. Since there is a retraction from $H$ to $F$, we have $\chi(F)=\chi(H)$. Choose an induced subgraph $J$ of $F$ of minimum order subject to $\chi(J)\ge4$. Every proper induced subgraph of $J$ is three-colorable, and hence $\chi(J)=4$. We will use two consequences of this choice.

\begin{lemma}\label{lem:critical}
The graph $J$ is three-edge-connected, and $J-\{a,b\}$ is connected for every $ab\in E(J)$.
\end{lemma}
\begin{proof}
If a nontrivial cut has at most two edges, color each side with three colors and permute the colors on one side uniformly at random. The probability of a conflict is at most $2/3$, a contradiction. If deleting $a,b$ disconnects $J$, partition the remaining vertices into two nonempty sets with no edges between them. Color each set together with $a,b$, and permute one coloring to agree with the other on the edge $ab$. The combined coloring is again a contradiction.
\end{proof}

If $H$ contains a four-clique, so does $F$, since a homomorphism is injective on a clique. In this case $J=K_4$. Otherwise $J$ has at least five vertices. The next reduction and the iteration apply to both cases.

\subsection{A distribution on copies}

Use one position at each vertex of $J$. At position $i$ we have a label $X_i$ with a finite set of possible values. The \emph{reference law} is a product of rational probability measures $\mu_i$. A \emph{record} specifies values of functions of a single label or of two labels on an edge of $J$. A \emph{planted law} is a joint distribution on the labels. We say that its cost on $ij\in E(J)$ is at most $K$ if
\begin{equation}\label{eq:domination}
 \Pr_{\rm pl}(X_i=x,X_j=y)\le K\mu_i(x)\mu_j(y)
\end{equation}
for all $x,y$. A common cost bound also holds at each single position by summation.

\begin{lemma}\label{lem:graph}
Suppose a planted law of cost at most $K$ on every edge gives a fixed record with probability one, and the reference probability of this record is at most $\rho$. Then there are arbitrarily large $n$-vertex graphs $G$ with $|\T_H(G)|\le\rho n^h$ from which at least $n^2/(h^2|V(F)|^2K)$ edges must be deleted to destroy all copies of $H$.
\end{lemma}
\begin{proof}
Put $f=|V(F)|$. Take $f$ parts of size $N=n/f$, indexed by the vertices of $F$. In the parts of $J$ use the labels in their reference proportions, and elsewhere use a single constant label. Choose $N$ sufficiently divisible. Join vertices only between parts adjacent in $F$. On an edge of $J$ require all the prescribed tests on this edge and at its two ends. Include every other allowed pair.

Composing an injective homomorphism $H\to G$ with the projection onto the parts gives a homomorphism $\varphi:H\to F$. Its restriction to $F$ is an automorphism. Hence the edges of $J$ are all covered by edges of the copy on the distinguished $f$ vertices of $F\subseteq H$. For any fixed $\varphi$, in a uniform independent choice from the prescribed parts these vertices give the record with probability at most $\rho$. There are at most $\rho N^h$ injective homomorphisms with this projection. Summing over at most $f^h$ projections gives $|\Aut(H)|\,|\T_H(G)|\le\rho n^h$.

Now fix a retraction $H\to F$. In part $i$, divide the representatives of each label equally among the $a_i$ vertices in the fiber of $i$. Draw the planted labels, then choose a uniform representative for each vertex of $H$ independently in its designated set for that label. This gives an injective copy of $H$. The designated sets determine the preimages of the ends of any host edge. Between parts $i,j$ the probability of using a given edge is at most $Ka_i a_j/N^2\le Kh^2/N^2$, by \eqref{eq:domination} and its one-position consequence. Here we use that $J$ is induced in $F$. Every set meeting all copies has at least $N^2/(Kh^2)$ edges.
\end{proof}

\subsection{Replacing a circuit by tests on edges}

The size of a Boolean circuit counts its input bits and gates. Gates have fan-in at most two and wires may be reused. An input bit may be any function of the label at one position. Computing a record entry has no circuit cost. The circuits are nonuniform, so we may fix codes and constants in advance. We count the gates and bits used to perform the specified operations. Following O'Dowd~\cite{OD}, we call one replacement of a circuit by a record and a smaller circuit a \emph{batch}.

For the proof put $\kappa=6/(2+3\log(7/2))$.

\begin{lemma}\label{lem:batch}
Let $\lambda_J=1/\kappa$ if $J=K_4$, and let $\lambda_J=4/3$ otherwise. There are a constant $C=C(J)$ and a finite nonempty list of vectors $(r_e:e\in E(J))$ of nonnegative reals such that the average of $r_e$ over the list is at most $\lambda_J$ for each edge $e$. For every vector on the list, every sufficiently large integer $k$ and every circuit of size at most $2^k$, there are a prescribed record and a new circuit of size at most $2^{(\log k)^C}$ with the following properties. The fresh labels have a fixed reference law independent of the old labels.
\begin{enumerate}
\item For every fixed assignment to the old labels accepted by the original circuit, the fresh labels can be planted so that the record holds and the new circuit accepts. Their cost on each edge $e$ is at most $2^{r_e+O_J(1/k)}$, uniformly in the old assignment.
\item On arbitrary labels, if the record holds and the new circuit accepts, then the original circuit accepts.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:batch}]
For an old size bound $s$ take $k=\lceil\log s\rceil$. For large $s$ the new size is at most $f(s)=2^{(\log\log s)^D}$ for a fixed integer $D>C$. Choose an integer $B>D$ and put $s_j=2^{\tw(j)^B}$. Then
\[
 f(s_j)=2^{(B\tw(j-1))^D}\le s_{j-1}
\]
for sufficiently large $j$. Choose $t_0$ large and fixed. Starting with size bound $s=s_{t+t_0}$, use $t$ batches with successive size bounds $s_{t+t_0},\ldots,s_{1+t_0}$.

At three positions take independent uniform strings of length $\lfloor s/20\rfloor$ in the reference law. Test by a circuit of size at most $s$ that their sum modulo two is zero. In the planting take two independent uniform strings and their sum. All pairs have their reference law. Apply the batches successively, planting conditional on the entire past. The costs on a fixed edge multiply. Indeed, apply the conditional bound at each old assignment and sum over all old assignments with the prescribed pair of labels.

Cycle through the list of vectors. At each edge the sum of the $r_e$ is at most $\lambda_J t+O_J(1)$. The error terms sum to $O_J(1)$ since the batch at size $s_j$ uses $k=\tw(j)^B$. Finally, record the input bits of the last circuit at their positions and condition on a most likely setting of those bits in the planting. There are at most $s_{t_0}$ bits and every assignment in the planting is accepted. This costs a factor of at most $2^{s_{t_0}}$. Thus the final cost on every edge is at most $K_0 2^{\lambda_J t}$ for a constant $K_0$ depending only on $J$.

Every assignment giving this record passes the initial test by backwards induction. The reference probability of the record is therefore at most $2^{-\lfloor s/20\rfloor}\le 1/\tw(t)$. Take
\[
 t=\left\lfloor\lambda_J^{-1}\log\frac{1}{h^2|V(F)|^2 K_0\eps}\right\rfloor .
\]
For sufficiently small $\eps$, Lemma~\ref{lem:graph} gives $\delta_H(\eps)\le1/\tw(t)$. Hence $\log^*(1/\delta_H(\eps))\ge t=\lambda_J^{-1}\log(1/\eps)-O_H(1)$, as required.
\end{proof}

\section{The construction for the four-clique}\label{sec:four}

With five positions, one can check multiplication by evaluating polynomials of degree two at five points. The constant term of the product is a linear combination of the five local products. We use this observation in Section~\ref{sec:extension}. We explain why the same approach to multiplication does not immediately apply to four positions.

Suppose each position has an input bit and some auxiliary data. An input is accepted if some choice of the auxiliary data passes all checks. Let all checks be equations requiring a sum of four local functions in an abelian group to vanish. Take their product group and let $S_i(x_i)$ be the set of possible contributions at position $i$ on input $x_i$. Suppose that for every accepting input, every pair of auxiliary data in fixed local alphabets occurs in a successful assignment. Then for every accepting input
\[
 S_1(x_1)+S_3(x_3)=-S_2(x_2)-S_4(x_4),
\]
since either pair of contributions can be completed by the other pair. For a rejecting input these sets must be disjoint. Fixing $x_3=x_4=0$, acceptance for $00,01,10$ in the first two positions forces acceptance for $11$. Thus this method alone cannot test all Boolean predicates.

We therefore allow quadratic equations on four positions. If a squaring equation fails, two interpolations make a positive fraction of a longer list fail. For each equation on this list, two integers $U,W$ are linear combinations of four local integers each. We test the vanishing of
\begin{equation}\label{eq:quartic}
 (U^2-W-Q^2 S)^2
\end{equation}
for a bounded integer $S$. The input is taken modulo $Q$ and the output is lifted to modulus $Q^2$. This choice keeps $S$ bounded independently of $Q$.

The main issue is to evaluate a sum of the quantities in \eqref{eq:quartic} using functions of pairs and a much smaller Boolean circuit. On the subspace where the four local integers sum to zero, the quartic terms we need can be written as a sum of polynomials on pairs. For a modular zero sum, the actual sum is a modulus times a bounded carry. Extracting this carry leaves polynomials of degree at most three with coefficients known only to the circuit. We express each such polynomial in three ways on disjoint groups of edges, up to lower degree terms. This allows three successive uses of the sign decomposition of O'Dowd~\cite[Lemmas 4 and 5]{OD}. The three roles in this decomposition have two overlapping pairs which know the respective exponents. To use these exponents at the next step we assign the terms so that every edge knows the weights it needs.

The probabilistic iteration, the use of exceptional coordinates and the idea of reading a short word follow~\cite{OD}. We include their proofs in the form needed when all pairs are edges. A joint test with seven colors lets the three edges of a triangle supply three words to the smaller circuit.

\step{How a batch is organized}
Throughout this section we take $J=K_4$ with positions $1,2,3,4$. Fix $k$ and put
\[
 s=\lceil(\log k)^8\rceil,\qquad P=2^{\lceil(\log k)^{20}\rceil}.
\]
Thus $P$ exceeds any fixed power of $k$ for large $k$, and $\log P=o(k)$. A batch consists of layers, one for each of the lengths
\[
 d=2^k,2^{k-1},\ldots,\qquad d>P^{200}.
\]
At length $d$ we start with a circuit of size at most $C_*d(\log k)^3$. We produce a circuit of size at most $C_*(d/2)(\log k)^3$ and some tests on vertices and edges. Here $C_*$ will be a sufficiently large absolute constant. Some additional conditions, involving exceptionally large terms, are checked for all the layers together by a circuit of size polynomial in $P$.

We first describe the reduction to arithmetic equations and the algebra used in a layer. The finite implementation and the tests for all the layers are given afterwards. In intermediate steps we use geometric random variables with unbounded support. These are used only in describing the sampling. We will discard a small proportion of samples and give all labels finite rational reference laws.

\subsection{From circuits to equations}\label{sec:equations}

Let $p_1,\ldots,p_s$ be distinct primes larger than $8k$ and put $Q=\prod_j p_j$ and $R=Q^2$. By Bertrand's postulate we may take one prime in each of $s$ successive dyadic intervals starting at $8k$. Then $\log Q=O(s\log k+s^2)$, so $R<P$ for large $k$. In particular $5$ is coprime to $Q$. We always use least nonnegative representatives for residues, unless a different choice is specified.

A local sum is a sum of four functions, each of the data at its own position. When an auxiliary value modulo $M$ is to be used linearly, it can be specified by three summands, one at each of the first three positions, computed modulo $M$. To plant a desired value, take these summands uniformly subject to the prescribed sum. Any pair has independent uniform entries even given that value. The same convention applies to bit strings by working modulo two separately on the bits. We call the summands shares.

\step{Increasing the number of erroneous squares}
We need a linear number of checks such that even a single incorrect square forces many failed checks. All linear equations below may have arbitrarily many nonzero coefficients.

\begin{lemma}\label{lem:squares}
Let $p>8k$ be prime and $k\le d\le2^k$. A list of $d$ equations $y_j=x_j^2$ over $\F_p$ can be replaced, using auxiliary variables, by $O(d)$ linear equations and at most $64d$ equations $b=a^2$ over $\F_p$. If the original equations hold then there is a choice of the auxiliary variables satisfying all the new equations. If some original equation fails, then for every choice satisfying the new linear equations at least $8d$ new square equations fail.
\end{lemma}
\begin{proof}
Put $m=\lceil d/k\rceil$ and pad with zero equations to obtain $m$ groups of $k$. Let $K=\F_p[T]/(f)$ with $f$ irreducible of degree $2k$. In each group interpolate the $k$ inputs at $k$ fixed distinct elements of $\F_p$ by a polynomial of degree less than $k$. This gives $m$ elements of $K$. Their squares have polynomial representatives of degree less than $2k$ even before reduction modulo $f$.

Choose $4m$ distinct points of $K$. Let $A$ be the polynomial over $K$ of degree less than $m$ taking the $m$ elements at the first $m$ points. Introduce a polynomial $B$ over $K$ of degree at most $2m-2$. At the first $m$ points require the standard representatives of its values to give the prescribed $y_j$ on the $k$ original interpolation points in the corresponding groups.

At every one of the $4m$ points $\alpha$ take the representative $P_\alpha(T)$ of $A(\alpha)$ of degree less than $2k$. Introduce a polynomial $D_\alpha(T)$ of degree less than $4k$ over $\F_p$, with $D_\alpha\bmod f=B(\alpha)$. At $8k$ distinct elements $t\in\F_p$ require
\[
 D_\alpha(t)=P_\alpha(t)^2 .
\]
Apart from these displayed squares, the requirements are linear over $\F_p$ and use $O(mk)$ equations, since an equality in $K$ costs $2k$ scalar equations. The evaluations are linear forms and need no separate verification if substituted directly.

For correct squares use $B=A^2$ and $D_\alpha=P_\alpha^2$. If an original square fails then $B\ne A^2$ by the choice of representatives at the first $m$ points. Hence $B(\alpha)\ne A(\alpha)^2$ at at least $2m$ points. At each of these, $D_\alpha-P_\alpha^2$ has at least $4k$ nonzero values among the $8k$ evaluations. Thus there are at least $8mk\ge8d$ failures among $32mk\le64d$ checks.
\end{proof}

\step{Boolean gates and the choice of modulus}
Give every internal Boolean wire three bit shares, using the same shares wherever the wire occurs. The input bits are already local. For each gate we have a Boolean predicate of bounded size on individual bits, interpreting the internal wires by parity. Include the predicate requiring the final output to be one. Distribute these predicates evenly among the $s$ primes. A predicate can be checked by a bounded number of linear equations and squares over its field. Indeed, negation and conjunction are represented by $1-x$ and $xy$, and $2xy=(x+y)^2-x^2-y^2$. The arguments are bits, and the auxiliary field elements are given by three shares. Therefore these checks imply the truth of every predicate.

There is an absolute $g$ such that each of the two counts at any prime, of linear equations and of squares, is at most $g(1+(C_* d(\log k)^3+1)/s)$. For any fixed $C_*$ this is at most $d$ for all sufficiently large $k$. Pad and apply Lemma~\ref{lem:squares}. Use shares for all additional field variables. The operands and results of the new squares are local sums. Combine the lists coordinate by coordinate by the Chinese remainder theorem, padding with zero equations. For each sum this can be done at the four positions separately. The resulting linear equations are local sums modulo $Q$. There are $O(d)$ of them and at most $64d$ squares modulo $Q$. The constants here are independent of $C_*$ once $k$ is sufficiently large. If all linear equations hold and the original circuit rejects, there are at least $8d$ incorrect squares modulo $Q$.

For a square $b=a^2\bmod Q$ introduce four local integers $u_i\in[0,Q-1]$ and four local integers $w_i\in[0,R-1]$. For a four-tuple $v$ write
\[
 \ell(v)=v_1+v_2+v_3+v_4,\qquad D(v)=v_1+2v_2+3v_3 .
\]
In addition to the linear equations above require
\begin{equation}\label{eq:four}
 \ell(u)=0\bmod Q,\qquad \ell(w)=0\bmod R,\qquad
 D(u)=a\bmod Q,\qquad D(w)=b\bmod Q.
\end{equation}
For a correct square, plant $u$ uniformly subject to its two equations. Given $u$, plant $w$ uniformly subject to $\ell(w)=0\bmod R$ and
\begin{equation}\label{eq:lift}
 D(w)=D(u)^2\bmod R.
\end{equation}
This implies the last equation of \eqref{eq:four}. In either choice, fixing any two coordinates determines the remaining two uniquely, since the difference between any two coefficients of $D$ is a unit in the corresponding ring. Each pair at this step is uniformly distributed, independently of the preceding data. Use independent choices at different coordinates.

The two carries $c_u=\ell(u)/Q$ and $c_w=\ell(w)/R$ are in $\{0,1,2,3\}$ when \eqref{eq:four} holds. Specify each carry by three shares modulo five on the first three positions.

Add the two local sum equations
\begin{equation}\label{eq:carry}
 \ell(u)=Qc_u\bmod 5,\qquad \ell(w)=Rc_w\bmod5 .
\end{equation}
The circuit for the next layer will check that the residues $c_u,c_w$ belong to $\{0,1,2,3\}$. Under \eqref{eq:four} and \eqref{eq:carry} this determines the carries exactly as integers. Finally specify by bit shares an integer $S$ in $[-110,110]$, using a fixed binary representation and checking the range in the next circuit. In the planting take $S=(D(u)^2-D(w))/R$, possible by \eqref{eq:lift} and the bounds on the entries. For each square take the nonnegative integer
\begin{equation}\label{eq:squareenergy}
 (D(u)^2-D(w)-RS)^2 .
\end{equation}
Whenever \eqref{eq:four} holds, an incorrect square forces this integer to be positive for every $S$.

\step{Checking all linear equations}
For each modulus $M\in\{5,Q,R\}$ pad the list of linear equations to length $h=bd$ for a sufficiently large absolute integer $b$. We need a linear map from $(\Z/M\Z)^h$ to $(\Z/M\Z)^{4h}$ such that a nonzero word gives at least $h$ nonzero entries. For a prime $p$ dividing $M$, a random $4h$ by $h$ matrix over $\F_p$ fails with probability at most
\[
 p^h 2^{4h} p^{-3h}=(16/p^2)^h<1.
\]
Lift a successful matrix to the corresponding prime power. For a nonzero word modulo that prime power, divide out the highest common power of $p$ and reduce modulo $p$. This gives the same distance bound. Combine the matrices by the Chinese remainder theorem.

Apply the map to the residuals of the equations, by applying it to their local summands at each position. For one resulting equation $\sum_i x_i=0\bmod M$ introduce $z_i$ at position $i$ and form two lists
\[
 y_i=[x_i+z_i]_M,\qquad y'_i=z_i ,
\]
where the brackets denote the least nonnegative representative. Plant the $z_i$ uniformly subject to $\sum_i z_i=0\bmod M$, independently across coordinates. At every pair each list separately has the uniform product law given the $x_i$. For each list $v=y,y'$ take the integer
\begin{equation}\label{eq:linenergy}
 (\ell(v)-MS_v)^2
\end{equation}
where $S_v\in\{0,1,2,3\}$ is specified by bit shares. For passing equations use $S_v=\ell(v)/M$ in the planting. On arbitrary data, if the equation fails then at least one of the two integers in \eqref{eq:linenergy} is positive.

Let $\mathcal E_1$ be the sum of \eqref{eq:linenergy} and $\mathcal E_2$ the sum of \eqref{eq:squareenergy}. The circuit for the next layer will check the specified ranges in both. The following implications will be used in this order.
\begin{enumerate}
\item If $\mathcal E_1<d$, all linear equations hold. In particular
\begin{equation}\label{eq:exact}
 \ell(u)=Qc_u,\qquad \ell(w)=Rc_w
\end{equation}
as integer equalities at every coordinate.
\item If also $\mathcal E_2<d$, the original circuit accepts.
\end{enumerate}
For an accepting circuit input we can plant all labels so far at cost one with $\mathcal E_1=\mathcal E_2=0$. Each use of shares, each pair in the choices \eqref{eq:four}--\eqref{eq:lift}, and each pair of masks $z_i$ has its prescribed product law conditional on the full past at that step. The two lists $y,y'$ need not be independent of each other.

\subsection{Algebra for the two sums of squares}\label{sec:algebra}

We call a function of the data at the two ends of one edge an edge function. A function at one vertex may also be put on any incident edge. In this section we distinguish the entries of $u,w,y,y'$ from the integers $S,S_v,c_u,c_w$ which the next circuit obtains from shares. We refer to the latter as the bounded integers. All quantities in a summand involving only the bounded integers and the moduli can be calculated without reading the entries of $u,w,y,y'$.

We will only need the two polynomials
\[
 t(v)=v_1^2v_2+v_1^3/3,\qquad q(v)=(v_1+v_2)^2 ,
\]
with the pair of indices $(1,2)$ changed to $(i,4)$ for $i\in\{1,2,3\}$, and powers of individual entries. To see this, let $i,j,l$ be a permutation of $1,2,3$ and put $L=\ell(v)$. For $b=1,2$ we have
\begin{equation}\label{eq:three}
 2v_i^b v_jv_l=v_i^b\big((v_i+v_4)^2-v_j^2-v_l^2\big)
             +v_i^b\big(L^2-2L(v_i+v_4)\big).
\end{equation}
The first part is a sum of edge functions. In the second part take the powers of $L$ outside. What remains is a combination of individual powers and the terms $v_i^b v_4$, which are obtained from $q,t$ on $(i,4)$ and the single powers.

In expanding \eqref{eq:squareenergy} we apply \eqref{eq:three} to each monomial on three distinct positions in $D(u)^4$. For the mixed term use
\[
 6D(u)^2D(w)=D(u+w)^3-D(u-w)^3-2D(w)^3
\]
and apply \eqref{eq:three} to each cube. All powers of $L$ in the remainders are known to the circuit by \eqref{eq:exact} for $v=u,w,u+w,u-w$. The term $D(w)^2$ is already an edge sum. In the terms containing $S$, for distinct $i,j\in\{1,2,3\}$ and the remaining index $l$ use $2v_iv_j=(L-v_l-v_4)^2-v_i^2-v_j^2$. In \eqref{eq:linenergy}, $\ell(v)^2$ is an edge sum and only linear terms and constants remain.

We have obtained three types of terms in each energy.
\begin{enumerate}
\item Edge functions independent of the bounded integers. Those for \eqref{eq:linenergy} each use only one of the two lists.
\item A fixed rational multiple of $Q^a R^b 5^c$ times a bounded integer times one of
\[
 t(v),\quad q(v),\quad v_i^j\quad (1\le j\le3).
\]
Here $v$ may be $u,w,u+w,u-w$ or one of the two linear lists. For a linear list only $j=1$ is needed. The integer factor is a fixed bounded function of the bounded integers, determined by the expansion.
\item Terms depending only on the bounded integers and moduli.
\end{enumerate}
In type (ii), each $t$ and $q$ involves position 4 and one other position. All powers $a,b,c$ and the number of terms per coordinate are absolutely bounded. The expansion of $\mathcal E_1$ requires no carry equalities. The expansion of $\mathcal E_2$ is used only after \eqref{eq:exact} is established. This distinction is needed because even one wrong carry could change the polynomial calculation.

\subsection{Assigning the coefficients to edges}\label{sec:splits}

For a term of type (ii) we want to distribute its bounded coefficient among the edges so that each edge sees a distribution independent of the coefficient. All auxiliary data in this section are sampled independently across coordinates, conditional on the arithmetic data. We first give the construction for a single sign.

\step{Splitting a sign}
Use the following decomposition from~\cite[Lemmas 4 and 5]{OD}. For a prescribed sign $\sigma\in\{-1,1\}$ choose $i,a_0$ independently and uniformly in $\Z/3\Z$, a fair bit $e$, and an independent integer $n\ge0$ with probability $2^{-n-1}$. Put $j=i+e$, $\tau=(-1)^e\sigma$ and $b_n=2^n-1$. Define
\[
 H_{a_0}=\tau b_{n+1},\qquad H_r=-\tau b_n\quad(r\ne a_0),\qquad
 F=(\tau,n,a_0).
\]
There are three sets of data, which we call roles,
\[
 A:(i,e,H_i),\qquad B:(i,F),\qquad C:(j,F).
\]
Store $H_i$ by its sign and the exponent $m_A$ in $|H_i|=2^{m_A}-1$, with a fixed convention for zero. The exponents at $B,C$ are both $m=n+1$. We shall use two facts,
\begin{equation}\label{eq:offset}
 m_A=n+\one_{\{i=a_0\}}\le m,\qquad
 \text{both $A$ and $B$ know $m_A$, and both $B$ and $C$ know $m$.}
\end{equation}

Each role has a law independent of $\sigma$. For $A$, conditional on $i,e$, the probability of zero is $1/3$ and that of each signed value $\pm b_r$ is $2^{-r}/3$ for $r\ge1$. For $B$ or $C$ the sign $\tau$ is uniform given the local index, $n$ and $a_0$.

Write $u_r=\tau-3H_r$, and define $c_0=0$ and $c_{r+1}-c_r=-2u_r$ cyclically. This is possible since $\sum_r H_r=\tau$. Set
\[
 X=3(-1)^e H_i,\qquad Y=u_i-c_i,\qquad Z=c_j .
\]
Thus $X+Y+Z=\sigma$ in both cases $e=0,1$. The three coefficients are determined by roles $A,B,C$, respectively. Each is symmetric about zero conditional on its own exponent. Each has the form $b2^{m_*}+b'$ for its own exponent $m_*$, where $b,b'$ belong to a fixed finite set of rationals with denominators dividing two. They can be determined from the bounded fields and a zero test on the exponent.

A bounded integer $h$ is half the sum of $2H$ signs, taking $H+h$ positive signs and $H-h$ negative signs for a fixed $H\ge|h|$. Use a separate splitting for each of the $2H$ signs, even if $h=0$. Factors such as $1/2$ are kept outside the splitting. Whenever a role is used on several edges, each receives a copy of the same data. Copies and all the preceding formulas are checked by the circuit. In particular, the checks on $H_i$ require only sign and exponent comparisons.

\step{The three polynomial identities}
Write $x,z,w$ for the entries of $v$ at positions $1,2,3$ in some order, $y$ for the entry at 4, and $L=x+y+z+w$. Refer to an edge by its two entries, writing $xy$ for the edge between the positions of $x$ and $y$. Put
\[
 t_x=x^2y+x^3/3,\qquad q_a=(a+y)^2,\qquad r_a=a+y
 \quad(a\in\{x,z,w\}).
\]
At one splitting with $X+Y+Z=\sigma$ we express $\sigma f$ as $XA_f+YB_f+ZC_f$ plus terms of lower degree in the entries, treating $L$ as known. The notation $A_f,B_f,C_f$ lists the three polynomials and specifies the roles of the edges carrying them. Give role $B$ to every unused edge with zero contribution.

\step{The cubic}
Use
\[
 \begin{array}{c|l|l}
 &\text{polynomial}&\text{edges}\\ \hline
 A_t & t_x&xy\\
 B_t & -2x^3/3-x^2(z+w)&xz,xw\\
 C_t & (y+z+w)^2y-(y+z+w)^3/3&yz,yw,zw .
 \end{array}
\]
The coefficient of $yzw$ in $C_t$ is zero. Thus each row is a sum of functions on its listed edges. A term depending on one vertex alone can be assigned to any listed incident edge. We have
\begin{align}
 \sigma t_x-XA_t-YB_t-ZC_t
   ={}&L(\sigma-X)x^2+LZ(z^2+w^2-q_z-q_w)\notag\\
     &+L^2Z(r_z+r_w)-2L^3Z/3 .\label{eq:t}
\end{align}
Indeed, $t_x-B_t=Lx^2$ and
$t_x-C_t=Lx^2+2Lxy-L^2(x+y)+L^3/3$. Now use
$2xy=2Ly+z^2+w^2-q_z-q_w$ and $y-x=r_z+r_w-L$.

\step{The quadratic}
Let $a,b,c$ be a permutation of $x,z,w$. Use
\[
 \begin{array}{c|l|l}
 &\text{polynomial}&\text{edges}\\ \hline
 A_q &q_a&ay\\
 B_q &y^2-a^2-2a(b+c)&ab,ac,cy\\
 C_q &(b+c)^2&bc .
 \end{array}
\]
Here $q_a-B_q=2La$ and $q_a-C_q=2L(a+y)-L^2$. Hence
\begin{equation}\label{eq:q}
 \sigma q_a-XA_q-YB_q-ZC_q
   =2L(\sigma-X)a+2LZ(r_c-c)-L^2 Z .
\end{equation}
When this quadratic comes from \eqref{eq:t}, take $b=x$, so no term uses $xy$.

\step{Linear terms and single powers}
For $r_c$ use $A_r=y+c$ on $cy$, $B_r=-a-b$ on $ab$ and $C_r=-a-b$ on $ac,bc$, placing $-a$ on $ac$ and $-b$ on $bc$. Thus
\begin{equation}\label{eq:r}
 \sigma r_c-XA_r-YB_r-ZC_r=L(Y+Z).
\end{equation}
For a power of a single entry use the same power on all three incident edges, with no remainder. At a position $i\le3$ give role $A$ to $i4$ and $B,C$ to the other two edges. At position 4 use $14,24,34$ in this order. In particular the terms of the linear equations use no assumption on $L$.

\subsection{The data on each edge}\label{sec:local}

Apply the identities of Section~\ref{sec:splits} recursively to each term of type (ii). This gives a tree of depth at most three. At a node, expand each occurrence of $L$ by \eqref{eq:exact}, keeping fixed rational factors and powers of the moduli outside. In a remainder the coefficients $\sigma-X$, $Z$ and $Y+Z$ are each a sum of a bounded scalar and a bounded multiple of a power of two. The exponents used for these multiples are $m_A$, $m$ and $m$, respectively. The circuit determines the bounded numerators for the children, and each such numerator is split into a fixed number of signs as above. Keep all terms of this formal expansion, including those whose target happens to be zero. The tree and all edge assignments are therefore fixed in advance.

Every edge contributing at a descendant knows all the powers of two used in its weight. To see this, consider the two remainders \eqref{eq:t} and \eqref{eq:q}.
\begin{enumerate}
\item In \eqref{eq:t} the term with $\sigma-X$ uses the three edges $xy,xz,xw$, which all know $m_A$. All other descendants use only edges different from $xy$, which know $m$. For $r_z,r_w$ this follows from \eqref{eq:r}, and for $q_z,q_w$ it follows from the choice $b=x$ and the next observation.
\item In \eqref{eq:q} the single entry $a$ uses $ay,ab,ac$, which know $m_A$. The two terms $r_c,c$ use only $cy$ and edges of the triangle $123$, which know $m$. In particular none of the descendants uses $by$.
\end{enumerate}
Each term of degree zero has the form
\begin{equation}\label{eq:scalar}
 \gamma\, z_0\, 2^\ell ,
\end{equation}
where $\gamma$ is one of a fixed number of rational multiples of products of powers of the moduli, $z_0$ is a bounded signed integer and $\ell$ is a sum of at most three exponents. The next circuit knows these data.

The collection of roles on a given edge for one tree at one coordinate will be called a symbol. Its law is a product. Indeed conditional on the preceding levels, every prescribed sign is fixed, and the law of each single role is independent of that sign. We sample the splittings at a given level independently conditional on the preceding ones. This proves the assertion by induction. Checking agreement of copies, the prescribed targets and all splitting rules takes $O(\log k)$ gates per coordinate when all exponents are $O(k)$, since there are boundedly many nodes. No power of two with a large exponent is expanded at this stage.

Write $m_e(v)$ for the exponent at edge $e$ at a node $v$ and put
\begin{equation}\label{eq:scale}
 D_e=\max_v 2^{\sum_{u\preceq v} m_e(u)} ,
\end{equation}
where the sum is over the node and its ancestors. Include all nodes, including those where this edge makes no contribution. An inherited power of two is at most the power given by the exponent on that edge, by \eqref{eq:offset}. In the planting, all three edges of $123$ have identical $D_e$, which dominates that on every other edge, since role $A$ is always assigned to an edge incident to 4.

\begin{lemma}\label{lem:tails}
For $T\ge2$ the distribution at each edge satisfies
\[
 \Pr(D_e>T)=O\big((1+\log T)^2/T\big),\qquad
 \E D_e^2\one_{\{D_e\le T\}}=O\big(T(1+\log T)^2\big).
\]
Let $J_e$ be the contribution of this edge from all its nodes at one coordinate, excluding \eqref{eq:scalar}. For fixed original entries and bounded integers, we have
\[
 |J_e|\le C P^4 D_e,\qquad \E J_e\one_{\{D_e\le T\}}=0 .
\]
\end{lemma}
\begin{proof}
Each exponent sum in \eqref{eq:scale} has at most three independent terms. Each exponent has point probabilities at most $C2^{-j}$ at $j\ge0$. Thus the probability at any given exponent sum $l$ is $O((l+1)^22^{-l})$. Summing this bound and using the bounded number of nodes gives both inequalities for $D_e$. For the size bound on $J_e$, every factor from a local value or a carry times its modulus is $O(P)$, and the total degree counting these factors is at most four. The weights are included in $D_e$. For each node condition on all local exponents and on the bounded fields of its strict ancestors on the edge. Its inherited weight is then known, even when an ancestor with role $B$ is used to determine $m_A$. The truncation is also fixed. The product law implies that the coefficient at this node remains symmetric. The bounded fields determining the target at this node enter only through the choice of sign. Thus every truncated term has mean zero.
\end{proof}

\subsection{Finite labels for the splittings}\label{sec:finite}

We now give the finite implementation. All lists of $O(d)$ coordinates can be handled as a bounded number of arrays of length $d$, padding if needed with zero contributions and sampling the prescribed auxiliary data there too. Within an array fix one tree and edge. The $d$ symbols have the independent law from Section~\ref{sec:local}. Define
\[
 T=d/P^{32},\qquad M=P^{80}.
\]
A symbol at edge $e$ is exceptional if $D_e>T$. A prefix of its array's representation must specify all exceptional locations and the entire symbols there. Reading a later layer must not be necessary for learning which entries were exceptional at an earlier one.

\begin{lemma}\label{lem:prefix}
There is a finite abelian group with a deterministic decoder from its elements to arrays or a failure symbol. For a uniform group element the following hold.
\begin{enumerate}
\item There is a set of good arrays of original probability at least $1-O(P^{-10}+2^{-2k})$. For each good array $w$ of original probability $\pi(w)$, the probability of decoding $w$ is at least $(1-O(P^{71}/d))\pi(w)$.
\item A specified direct factor of the group, the prefix, gives the locations and full data of all exceptional symbols on any successful decoding. There are at most $M$ such locations and all exponents in the array are $O(k)$. Reading the prefix takes $P^{O(1)}$ gates.
\item The full decoding, including addition of two group elements, takes $O(d(\log k)^3)$ gates.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:tails} the exceptional probability $p$ is at most $P^{35}/d$ for large $k$. Partition the array into $M$ equal intervals. Exclude arrays having two exceptions in one interval. The loss is $O(d^2p^2/M)=O(P^{-10})$. Divide the intervals into blocks of length $b=2^{\lceil\log k\rceil}$. These divisions are possible since the sizes are powers of two. Exclude also arrays in which the sum of all exponents in a block exceeds $C_0k$. Each symbol has a fixed number of independent exponents with a bounded exponential moment at $3/2$. By Markov's inequality and a union bound over at most $2^k$ blocks the further loss is $O(2^{-2k})$ for a sufficiently large constant $C_0$. All remaining arrays are good.

\step{The prefix}
For an interval of length $l$ choose either no exception or one exceptional symbol $z$ with all exponents at most $C_0 k$. The respective relative weights are $1-p$ and $l\pi_1(z)$, where $\pi_1$ is the one-symbol law. For an exception take an independent uniform location in the interval. These are precisely the probabilities of the permitted patterns, normalized after canceling $(1-p)^{l-1}$. Thus the probability of any permitted pattern is at least its original probability.

There are $k^{O(1)}$ possible exceptional symbols after the cutoff. The number $1-p$ is rational with denominator of $O(k)$ bits. Indeed every exponent on a nonexceptional symbol is at most $\log T+O(1)$, since all nodes are included in $D_e$. The denominators come from powers of two with bounded extra factors. Hence the weights, after clearing denominators, are integers of $O(k)$ bits. Use a uniform cyclic group element of order their sum to choose the outcome by interval comparisons. Use another cyclic factor for the address. The product over intervals is the prefix. Its circuit cost, including group addition, is $M k^{O(1)}$, which is $O(d)$ as well as polynomial in $P$.

\step{Ordinary entries}
Given the exceptional pattern, the symbols at unmarked coordinates in the original law are independent, with each entire symbol conditioned on being nonexceptional. To generate them, use two independent trials per block of the unconditioned single-symbol laws, choosing the first successful trial. A trial fails if any generated symbol is exceptional or its supply of randomness runs out. If both trials fail the decoder reports failure.

For the unconditioned law take independent uniform bits and trits for the bounded fields. The exponent at $B,C$ is one plus a geometric variable with probabilities $2^{-j-1}$ at $j\ge0$. At $A$ use the zero branch with probability $1/3$, otherwise a fair sign and a shifted geometric variable. Use a tape of $C_1 k$ fair bits for all required geometric variables in one trial in a block, reading the number of zeros before the next one. Generate them only for the requested slots in their prescribed order. The constant $C_1$ can be chosen so every specified good block can be generated without exhausting the tape. Successful decoding always bounds every ordinary exponent by $C_1k+1$, whether or not the resulting array is good. The random choices give a direct product of cyclic groups of orders two and three.

For a block with $u$ unmarked coordinates, a specified good assignment to those coordinates of unconditioned probability $w$ is generated by either single trial with probability $w$. A trial succeeds with probability at most $(1-p)^u$. Therefore the two trials give this assignment with probability at least
\[
 w\big(2-(1-p)^u\big)
 =\frac{w}{(1-p)^u}\big(1-(1-(1-p)^u)^2\big).
\]
Compared with conditional sampling, the total relative loss over blocks is at most $(d/b)b^2p^2=O(P^{71}/d)$. This proves (i).

\step{Size of the decoder}
An interval address can be converted to its $l$ indicator bits in $O(l)$ gates by branching on successive bits. Use these bits to distribute the exceptional data in $O(l\log k)$ gates, since a symbol has $O(\log k)$ bits. Within a block, the tape and slot indicator lists have length $O(k)$. Compute prefix ranks by successive additions on $O(\log k)$ bits. Compact the positions of the ones on the tape in order and take successive differences to obtain geometric variables. To send them to the requested slots, sort the requests and the available variables together by rank, check that each request has a matching variable, and sort the slots back. Each sorting uses $O(k\log^2 k)$ comparisons by bitonic sorting~\cite{Batcher}, on words of $O(\log k)$ bits. Tape exhaustion and the tests for exceptions are decided in the same bound. This proves (ii) and (iii).
\end{proof}

\step{Placing the group elements}
Given the original data in a layer, perform all the splittings of a tree jointly over its four positions, independently across coordinates. Discard the sample if any of the six edge arrays fails to be good. For each edge choose uniformly a group element $s_e$ decoding to its array, independently over edges given the arrays. With an independent uniform $r_e$ put $r_e$ at one endpoint and $s_e-r_e$ at the other, in a fixed orientation. The reference distribution consists of independent uniform elements for all these labels.

Before renormalization, the pair of labels at the endpoints of $e$ has point probabilities at most
\begin{equation}\label{eq:cost}
 (1-O(P^{71}/d))^{-1}
\end{equation}
times its reference law. In fact, if the group has order $N$ and the array $w$ has $a_w$ preimages, any specified pair of endpoint pieces for this edge has probability at most $\pi(w)/(a_w N)$. Apply Lemma~\ref{lem:prefix}(i). Each other edge contributes at most one piece at this pair of positions. Those pieces are independent uniform conditional on all the group elements $s_e$ and the pieces for the observed edge. This remains true even if several edges were to receive copies of the same role. In bounding the surviving measure one may omit all the other goodness restrictions. Thus we have a bound for the full pair of labels, conditional on the entire history before the tree. All slots of a tree are treated together in this argument.

\subsection{The conditions checked by the circuits}\label{sec:circuits}

For either energy $\mathcal E_i$ the preceding construction gives an identity
\begin{equation}\label{eq:energy}
 \mathcal E_i=B_i+J_i^{\rm small}+J_i^{\rm large}+V_i .
\end{equation}
Here $B_i$ is the sum of the edge terms of type (i) in Section~\ref{sec:algebra}. Terms calculated from the nodes of a tree are included in $J_i^{\rm small}$ when that symbol is nonexceptional on the edge in question, and in $J_i^{\rm large}$ otherwise. The sum $V_i$ consists of terms of type (iii) and all constant remainders of the form \eqref{eq:scalar}. The formula requires correct splittings and, for $i=2$, the identities \eqref{eq:exact}.

Group $B_i$ by summand type, array and edge. For $J_i^{\rm small}$ take one group per tree, array and edge, summing all its contributions at the coordinates where the whole symbol there is nonexceptional. Use separate groups for the two lists in \eqref{eq:linenergy}. Let $\beta_i$ be the sum of the means of the groups in $B_i$ in the planting. Each such mean is fixed in advance, by the two-position distributions in Section~\ref{sec:equations}. In particular, even though $w$ is chosen after $u$, each pair of $w$'s is uniform conditional on the full $u$. Each group in $J_i^{\rm small}$ has mean zero by Lemma~\ref{lem:tails}. These means refer to the original sampling before any failures are discarded.

Put $\Delta=d/100$. Use a fixed constant $M_0$ exceeding the total number of groups for the two energies. On its edge, record the pass bit requiring each group to lie within $\Delta/M_0$ of its mean. Record also that every local decoding on its edge succeeds. We thus require
\begin{equation}\label{eq:small}
 |B_i-\beta_i|\le\Delta,\qquad |J_i^{\rm small}|\le\Delta .
\end{equation}
The checks on the edges use the actual labels there. In particular they do not require knowledge of the carries. In the planting we have $\mathcal E_i=0$, so \eqref{eq:small} implies
\begin{equation}\label{eq:target}
 |\beta_i+J_i^{\rm large}+V_i|\le2\Delta .
\end{equation}
The circuit at the next layer checks $V_i$. In Sections~\ref{sec:reading} and~\ref{sec:exceptional} we show how to obtain $J_i^{\rm large}$ and check \eqref{eq:target} at all layers together.

\step{The circuit for the next layer}
The new circuit at length $d$ checks the following conditions.
\begin{enumerate}
\item The integers given by the bit shares and the two carries given by shares modulo five have the prescribed ranges.
\item Every decoding succeeds, and the copies, signs and coefficients obey all the rules in Section~\ref{sec:splits}, using those integers.
\item The totals $V_1,V_2$ agree with two claimed numbers specified by fresh bit shares.
\end{enumerate}
The claims in (iii) use $O(k)$ bits each. Indeed, after clearing a fixed denominator there are $O(d)$ terms, with exponents $O(k)$ and moduli having $o(k)$ bits. Use fixed signed representations and reject invalid formats. In the planting these shares are drawn after the totals have been calculated.

Here is the cost of calculating a total in (iii). For each fixed factor $\gamma$ in \eqref{eq:scalar} we have $O(d)$ terms $z2^b$, with $z$ bounded and $b=O(k)$ after clearing fixed denominators. Separate positive and negative integers. In blocks of $O(k)$ terms, add a zero entry for each possible exponent as a designated place for its sum. Sort the entries within a block by exponent, placing that zero entry last for its exponent. Successive additions, restarting at each new exponent, give the counts at these designated places. Compact them in order and propagate binary carries through the $O(k)$ columns. This takes $O(k(\log k)^3)$ gates per block by the sorting bound above. The $O(d/k)$ block sums have $O(k)$ bits each and can be added in $O(d)$ gates in a balanced tree. The fixed number of final multiplications by known integers and additions cost $k^{O(1)}$ gates. This justifies (iii) even when a few individual exponents are as large as a constant times $k$.

By Lemma~\ref{lem:prefix} and the local checks in Section~\ref{sec:local}, the whole circuit has size $O(d(\log k)^3)$. It does not repeat the previous circuit or recalculate a dense linear map. The bound has an absolute implied constant for every fixed $C_*$ and all sufficiently large $k$, since the number of arrays was bounded independently of $C_*$. Choose $C_*$ large enough to give size at most $C_*(d/2)(\log k)^3$.

\subsection{Reading four words}\label{sec:reading}

Some entries in a long array must be supplied to a small circuit. The circuit has a short list of addresses, but cannot afford to search the array. We use the idea of reading a word from two parts of a record in~\cite[Lemmas 8 and 9]{OD}. The following version uses a cyclic group and a simultaneous check at three positions.

For $i=1,2,3$ the two readers at $i$ are the incident edges of the triangle $123$. At position 4 they are $24,34$. Each reader computes a list of addresses from the labels at its endpoints. The list and the label of the position being read determine a word of $m$ bits by the same rule for both readers. We assume the lists are also available to the circuit, with descriptions of at most $m$ bits.

\begin{lemma}\label{lem:read}
There are prescribed pass bits on edges, fresh labels and a circuit of size $m^{O(1)}$ which supplies the four words. On any assignment passing these checks the two lists at each position agree and all the words supplied are correct. For fixed old data with matching lists the fresh labels can be planted to pass all checks, with the following costs as $m\to\infty$,
\[
 \begin{array}{c|ccc}
 \text{edge}&12,23,31&24,34&14\\ \hline
 \text{cost}&7/2+O(1/m)&2+O(1/m)&1 .
 \end{array}
\]
\end{lemma}
\begin{proof}
By padding we may assume $m$ is sufficiently large. Take $N=14(2m+1)^6$. Fix an encoding of the $m$-bit words into $\{-1,1\}^N$ with first coordinate $+1$, followed by the $m$ systematic bits written as signs, such that
\begin{equation}\label{eq:sep}
 |\ip{z}{z'}|\le N^{2/3}\qquad(z\ne z')
\end{equation}
for distinct codewords. To obtain this, use independent random binary linear forms for the remaining coordinates. For each nonzero difference of messages, the contribution of these forms to the inner product is a sum of independent fair signs. The chance of absolute value exceeding $N^{2/3}-m-1$ is at most $2\exp(-\Omega(N^{1/3}))$ by the exponential moment bound for signs. Sum over fewer than $2^m$ differences.

\step{Fine colors}
A reader uses a vector $G$ in $(\Z/N^2\Z)^N$. Under the reference law all such vectors are independent and uniform, including both vectors when an edge reads both its endpoints. For a codeword $z$ define the color
\[
 c(z,G)=\left\lfloor\frac{[\ip{z}{G}]_{N^2}}N\right\rfloor
 \in\Z/N\Z .
\]
Here $[x]_h$ is the least nonnegative residue modulo $h$. For a fixed $z$, take a uniform base vector $G$ and target colors $t_1,t_2$ independent of $G$. Send to reader $j$ the vector
\[
 G_j=G+[t_j-c(z,G)]_N z\pmod{N^2}.
\]
Its color is $t_j$. Given the targets, the law of $G_j$ is uniform on its color class, since each vector $H$ in that class has exactly the $N$ preimages $H-qz$, $0\le q<N$. Use independent base vectors at different vertices.

At each vertex the circuit checks agreement of the lists. It requires the two reader vectors to satisfy
\begin{equation}\label{eq:direction}
 G_2-G_1=r z^*\pmod{N^2},\qquad 0<|r|<N,
\end{equation}
for some codeword $z^*$. The first coordinate determines the signed $r$. Every sign of $z^*$ can then be read and checked since $r$ and $-r$ differ modulo $N^2$. The circuit supplies the corresponding word. If this is wrong, the two colors computed by the readers using the true word have circular distance at most $N^{2/3}+1$, by \eqref{eq:sep} and \eqref{eq:direction}.

\step{Seven colors on a triangle}
Put $u=\lceil N^{3/4}\rceil$. For the triangle divide the circle of $N$ colors into seven consecutive intervals of equal size, numbered by $\Z/7\Z$. Discard the first and last $u$ places of each interval, leaving $H=N/7-2u$ places. The number of the interval is the coarse color. Each edge requires both true colors it computes to be in the retained interiors. Thus at a vertex whose word is wrong the two actual coarse colors must coincide.

Use cyclic indices $1,2,3$ and orient the triangle cyclically. Write $P_i,Q_i$ for the incoming and outgoing coarse colors calculated by the circuit using the supplied word at $i$, and $P'_i,Q'_i$ for the actual coarse colors calculated by the readers. Each edge $i\to i+1$ has an additional offset $b_i$, independently uniform modulo seven in the reference law. Its pass bit requires, in addition to the interior tests,
\begin{equation}\label{eq:seven}
 P'_{i+1}-Q'_i+b_i\in\{0,1\}\pmod7.
\end{equation}
The circuit checks that for a common $a\in\{0,1\}$ and $d_0=2a-1$ we have
\begin{equation}\label{eq:sevenpl}
 Q_i-P_i=d_0,\qquad P_{i+1}-Q_i+b_i=a\pmod7
 \quad\text{for every }i .
\end{equation}

If just one word is wrong, sum \eqref{eq:seven} over its two incident edges. The middle colors cancel, and the other two are correct. By \eqref{eq:sevenpl} the sum is $2a+d_0$, equal to $-1$ or $3$, impossible for two bits modulo seven. If $j=2$ or $3$ words are wrong, sum over the whole triangle. The sum is $3a+jd_0$, which is $-2$ or $5$ for $j=2$ and $-3$ or $6$ for $j=3$. None is a sum of three bits modulo seven. Thus all three words are correct.

In the planting take a fair $a$ and independent uniform $Q_i$ modulo seven, and set $P_i,b_i$ by \eqref{eq:sevenpl}. Choose the fine targets independently and uniformly in the corresponding interiors. At each vertex the targets differ, so \eqref{eq:direction} holds for the true word. For any edge, $Q_i,P_{i+1}$ are independent uniform coarse colors even given $a$. Consequently the triple $(Q_i,P_{i+1},b_i)$ is uniform on the $7^2\cdot 2$ allowed triples. Given the targets, the two vectors on that edge use independent base vectors. The cost on the edge is exactly
\[
 \frac72\left(\frac{N}{7H}\right)^2=\frac72+O(N^{-1/4}).
\]

\step{The fourth position}
Independently divide the circle into two halves, again dropping $u$ places at each end. Readers $24,34$ at 4 require membership in the first and second remaining intervals respectively. A wrong word is impossible by the distance bound following \eqref{eq:direction}. Plant independent uniform targets in those two intervals. The cost on either edge is $N/(N/2-2u)=2+O(N^{-1/4})$.

Finally, place the vectors and offsets for each edge at its two endpoints by independent uniform additive masks as in Section~\ref{sec:finite}. At any pair of positions, the other edges reveal only independent uniform pieces, so the costs calculated above apply to the entire pair. The record consists of the stated pass bits. All checks by the circuit involve only the lists, the fresh vectors and offsets, and the supplied words. They have polynomial size in $m$.
\end{proof}

\subsection{A single circuit for all exceptional entries}\label{sec:exceptional}

The final circuit of the batch includes the new circuit at the last layer. Its size is $O(P^{200}(\log k)^3)$. It also checks \eqref{eq:target} at all layers. We explain this latter check before establishing the correctness of any earlier circuit.

For each tree, the prefixes of its six edge arrays give all exceptional symbols, since the record already requires successful decoding on each edge. Use the circuits from Lemma~\ref{lem:prefix}(ii) to read these prefixes by adding the pieces on the endpoints. Require the three lists of exceptional addresses on triangle $123$ to coincide, and each other list to be contained in this common list. This passes in the planting by Section~\ref{sec:local}. The comparison is only of addresses. We will use the actual exceptional symbol on each edge separately in evaluating its contribution. This calculation needs no agreement yet between copies of a role.

We use just two fixed incident edges per vertex over the whole batch. At positions $1,2,3$ take the two edges in the triangle $123$ incident to that vertex. At position 4 take $24,34$.

For a linear equation the only terms of positive degree requiring a splitting are single powers. Use separate trees for different positions. At vertex $i\le3$ use $i4$ for role $A$, and at vertex 4 use $14$. Both readers at the required vertex then see the common list. In particular, on a tree for position 4, the circuit also checks that $24$ and $34$ have the entire common list, as holds in the planting. They supply the requested entries of the appropriate linear list at that vertex.

For the square equations take $i4$ for each tree rooted at $t$ or $q$ on $(i,4)$, with the same convention as above for single powers. All three edges in the triangle $123$ see the common list. At the requested coordinates read only the data at the first three vertices, including their $u,w$ entries and shares of the two carries. Use the proposed values
\begin{equation}\label{eq:omitvalue}
 u_4=Qc_u-\sum_{i=1}^3 u_i,\qquad w_4=Rc_w-\sum_{i=1}^3 w_i
\end{equation}
when evaluating the exceptional contributions of this tree. They will be justified only after the linear equations in this layer are known to hold.

At each vertex concatenate all requests for that vertex in a fixed order over all layers and trees, including layer and array indices. Each of the two edges assigned to that vertex can make the entire list from its own prefixes and obtain all answers from the label at the vertex. Use Lemma~\ref{lem:read} once for these four words. Pad addresses and answers to a common length bounded by $P^{O(1)}$ and at least $k$, so the additive errors in the costs are $O(1/k)$. All computations of the words ignore the labels introduced for the readings themselves.

There are at most $M$ requests per array and at most $k$ layers, with only a bounded number of arrays and trees per layer. A circuit of size polynomial in $P$ can thus calculate the two large sums at each length, using the returned entries and the coefficients computed directly from the exceptional symbols. It need only compare addresses within the lists. Include an edge's contribution at a common address just when that edge itself declares the symbol exceptional. Its entire symbol is then available, including all the ancestor data used for its weights. The circuit may reject inconsistent formats. All arithmetic here is on numbers of $O(k)$ bits, after clearing bounded denominators. To use the fixed means $\beta_i$ we precompute the permitted integer intervals. Finally, use the claims for $V_i$ at each layer to check \eqref{eq:target}.

The total size of the final circuit is $P^{O(1)}\le 2^{(\log k)^C}$ for a fixed $C$. All record entries are prescribed pass bits.

\subsection{Verification of the construction}\label{sec:proof}

\step{Soundness}
Suppose the labels give a record attained in the planting and the final circuit accepts. Successful decoding at the edges and Lemma~\ref{lem:read} justify all the entries read directly. In particular $J_1^{\rm large}$ in \eqref{eq:target} is correct at every layer. For now the $V_i$ and the substitutions \eqref{eq:omitvalue} are only claims. Proceed backwards through the layers. Suppose the circuit produced by the current layer accepts. The checks of Section~\ref{sec:circuits} justify the ranges, the splitting identities, and both claimed values. Apply \eqref{eq:energy} first for the linear equations. By \eqref{eq:small} and \eqref{eq:target},
\[
 0\le\mathcal E_1\le4\Delta<d.
\]
All linear equations hold, so the carries in \eqref{eq:exact} are correct. Thus \eqref{eq:omitvalue} is correct at every omitted entry and the computed $J_2^{\rm large}$ is the actual one. We can now use \eqref{eq:energy} for $\mathcal E_2$ as well, giving $\mathcal E_2\le4\Delta<d$. By Section~\ref{sec:equations} the input circuit of this layer accepts. Backwards induction proves part (ii) of Lemma~\ref{lem:batch} for $K_4$.

\step{Success probability}
For any accepting old assignment, plant the arithmetic data in Section~\ref{sec:equations}. Perform the splittings, choose the seeds on good arrays and specify the claimed scalar sums by shares. Discard failed samples without intermediate renormalization. Each successful choice produces an accepting input for the next layer. Conditional on the past before the current layer we have the following bounds.
\begin{enumerate}
\item Each group in $B_i$ has variance $O(dP^8)$. For $\mathcal E_1$ fix the local sums before choosing the masks and use independence across coordinates within either list. For $\mathcal E_2$ fix the operands and results before choosing $u,w$. Each edge law is fixed and choices are independent over the coordinates. The grouped polynomials have magnitude $O(P^4)$ per coordinate. Thus the probability of a failure of these edge tests is $O(P^8/d)$.
\item Given all original entries and bounded integers, before discarding any splittings, Lemma~\ref{lem:tails} bounds the variance of each group in $J_i^{\rm small}$ by $O(dP^8Tk^2)$ and gives mean zero. We use independence across coordinates. The failure probability is $O(P^8Tk^2/d)=O(k^2/P^{24})$.
\item The probability that any array fails the goodness condition of Lemma~\ref{lem:prefix} is $O(P^{-10}+2^{-2k})$.
\end{enumerate}
The sum of the failure probabilities over at most $k$ layers is $O(1/k)$. The two energies vanish in the planting, so \eqref{eq:target} holds whenever the grouped tests pass. The exceptional address conditions hold and the readings can always be made.

\step{Cost}
For each fixed pair of positions use the fresh pair bound conditional on the full past at every sampling step. The arithmetic choices and bit shares cost one. When an entire tree is sampled, use \eqref{eq:cost}, which bounds the surviving measure before renormalization. Additional restrictions can only decrease that measure. Summing over full histories that agree at the pair of positions gives the product of the bounds, as in Section~\ref{sec:iteration}. Thus the total factor from the trees is at most
\[
 \exp\left(O\left(\sum_d P^{71}/d\right)\right)=1+O(1/k).
\]
Condition once on success of all the layers, at cost $1+O(1/k)$. By Lemma~\ref{lem:read} we obtain the required costs with $r_e=\log(7/2)$ on $12,23,31$, $r_e=1$ on $24,34$, and $r_e=0$ on $14$. The random choices retained in the reference laws are finite and rational. Permuting the four positions gives a list of $24$ vectors. The average at each edge is $(2+3\log(7/2))/6=1/\kappa$. This proves Lemma~\ref{lem:batch} for $J=K_4$.\hfill$\square$

\section{The construction with at least five vertices}\label{sec:extension}

It remains to prove Lemma~\ref{lem:batch} for the graph $J$ chosen in Section~\ref{sec:iteration} when $|V(J)|\ge5$. We can now replace the multiplication checks by linear relations among local functions. We must still express the sum of squares of those relations using the edges of $J$. A product on a nonedge can be treated by a quadratic identity if its ends are joined by three internally vertex-disjoint paths. The two conclusions of Lemma~\ref{lem:critical} allow us to reduce each relation to a family of equations in which all the required products have this property or lie on edges. Throughout this section $J$ is fixed, and all implicit constants may depend on $J$.

\subsection{Paths between positions}

Call two vertices of $J$ \emph{strong} if they are adjacent or joined by three internally vertex-disjoint paths. The path calculation of O'Dowd~\cite[Lemma 3 and Section 7]{OD} allows us to handle a product on a strong pair. The next lemma will allow us to split a modular sum into sums of three terms.

\begin{lemma}\label{lem:chain}
For every edge $e=ab$ of $J$ there are distinct vertices
\[
 a,c_1,\ldots,c_s,b,\qquad s\ge1,
\]
such that consecutive vertices are strong. If $s>1$, the only edge of $J$ among the displayed vertices is $ab$.
\end{lemma}
\begin{proof}
The graph $J$ is two-connected. Indeed, if $a$ is a cut vertex then each component of $J-a$ has at least three vertices by the minimum degree condition. Deleting $a$ and any neighbor disconnects $J$, contrary to Lemma~\ref{lem:critical}.

If $J-ab$ is two-connected, take two internally disjoint paths from $a$ to $b$ in it. Their interiors are nonempty. Take a shortest path joining these interiors in $J-\{a,b\}$, with ends $x,y$ on the first and second paths. There are three internally disjoint paths from $x$ to $a$. Use the first path towards $a$, the first path towards $b$ followed by $ba$, and the joining path followed by the second path towards $a$. The same holds with $b$ in place of $a$. Take $s=1$ and $c_1=x$.

Otherwise $J-ab$ is connected and has no bridge since $J$ is three-edge-connected. Each cut vertex separates $a$ and $b$, since restoring $ab$ makes the graph two-connected. It follows that the blocks form a chain from $a$ to $b$. Indeed every cut vertex lies on the path between their blocks in the block-cut tree, and its deletion gives exactly two components. Let $c_1,\ldots,c_s$ be these cut vertices in order. Consecutive vertices in the displayed list are joined by two internally disjoint paths in their block and a third path through the other blocks and $ab$. They cannot be adjacent, since deleting the pair separates the nonempty interior of their block from the rest. Nonconsecutive vertices lie in no common block of $J-ab$. This proves the lemma.
\end{proof}

\subsection{An incidence graph and a flow}\label{sec:flow}

For each edge $e=ab$ fix a list as in Lemma~\ref{lem:chain} and let $T_e=\{a,b,c_1\}$. Construct a bipartite graph with classes $V(J)$ and $E(J)$, joining $v$ to $e$ when $v\in T_e$. Even if $T_e=T_f$, we use distinct nodes for $e$ and $f$. This incidence graph is connected since each edge $ab$ is represented by a path from $a$ to $b$.

Suppose we want to impose $\sum_v x_v=0$ in $\Z/Q\Z$ where each $x_v$ is local. Assign a variable $t_{v,e}$ to each incidence. At position $v$ store all but one of these variables and define the remaining one locally so that
\begin{equation}\label{eq:flow}
 \sum_{e:v\in T_e}t_{v,e}=x_v .
\end{equation}
For each $e$, place a further variable at each of $c_2,\ldots,c_s$ on its list. The reference laws of all stored variables are independent uniform. The requirements are
\begin{equation}\label{eq:flow2}
 \sum_{v\in T_e}t_{v,e}=0,\qquad
 \text{the further variables on the list are copies of $t_{c_1,e}$.}
\end{equation}
Summing the first equations over $e$ forces the desired equation by \eqref{eq:flow}.

\begin{lemma}\label{lem:flow}
If $\sum_v x_v=0$, the requirements \eqref{eq:flow2} can be met with the reference product law on every edge, conditional on the entire input.
\end{lemma}
\begin{proof}
Orient the incidences from the vertex class to the edge class. Equations \eqref{eq:flow} and \eqref{eq:flow2} prescribe net outflows $x_v$ at vertices and zero at edge nodes. On any connected graph with balanced demands the number of flows over $\Z/Q\Z$ is $Q^{m-n+1}$ for $n$ nodes and $m$ edges. Indeed assign the non-tree edges arbitrarily and solve on a spanning tree from the leaves. Choose such a flow uniformly and make all the indicated copies.

Fix $uv\in E(J)$. Prescribe all stored variables at $u,v$. By \eqref{eq:flow} this fixes the incidences there. Each copy at $u$ or $v$ fixes an additional incidence $t_{c_1,e}$. All these additional incidences are distinct, and none of the three vertices of their triples lies in $\{u,v\}$. Indeed, for each such prescription one end of $uv$ occurs among $c_2,\ldots,c_s$ on that particular list. By Lemma~\ref{lem:chain} the other end lies outside the list.

Delete $u,v$ and all prescribed incidences, updating the demands. The remaining graph is connected. Each edge of $J-\{u,v\}$ still has its two endpoint incidences, since the extra prescriptions only remove third incidences. Moreover every edge node remains attached to a vertex. This is clear for a node with no extra prescription, and one with an extra prescription retains both its real ends. The remaining demands are balanced since the demands at $u,v$ have already been met. The flow count now gives the same positive number of completions for every prescription.
\end{proof}

\subsection{A quadratic identity for a strong pair}\label{sec:path}

We include the calculation from~\cite[Lemma 3 and Section 7]{OD} in a form allowing arbitrary values at the two ends, as required here. Let $i,j$ be strong nonneighbors, with local values $y_i,y_j$ in $[0,Q-1]$. Introduce one auxiliary residue $Z_v$ at each vertex of three internally disjoint paths from $i$ to $j$, shared at the two ends. Write $D=Z_j-Z_i$ and $b=y_i+y_j$. For differences $d_e$ along a list with positive rational lengths $\ell_e$ summing to $L$, use the identity
\begin{equation}\label{eq:variance}
 V=\sum_e d_e^2/\ell_e-\left(\sum_e d_e\right)^2/L
   =\frac1L\sum_{e<f}\ell_e\ell_f(d_e/\ell_e-d_f/\ell_f)^2 .
\end{equation}

Give each of the first two paths positive rational lengths summing to one, with all internal partial sums distinct across the two paths. Take the successive differences of $Z$ towards $j$. On the first path add $y_i$ to the first and $y_j$ to the last difference. On the second subtract them. The two totals are $D+b,D-b$. For the last list start with a fictitious step from $i$ to $j$ of length $1/2$, then follow the third path backwards in unit steps until reaching the neighbor of $i$. Use ordinary differences along this list. The initial term in the first sum of \eqref{eq:variance} is $2D^2$, and the subtracted term is local to the last neighbor and $i$. Adding the three expressions gives
\begin{equation}\label{eq:path}
 V_{ij}=V_1+V_2+V_3
       =\text{a sum of edge functions}-2(y_i+y_j)^2 .
\end{equation}

All three lists can be given constant slopes modulo $Q$. Choose $Z_i,Z_j$ independently uniformly and use slopes $D+b,D-b,2D$ in the three lists. This determines all internal values. Each $Z_v$ has the form $Z_i+tD$ plus a fixed translate depending on $y_i,y_j$, where the parameters $t$ are $0,1$, the internal partial sums and the successive odd integers $3,5,\ldots$ on the third list. All are distinct. Choose the primes in $Q$ large enough in terms of $J$ so that all denominators and all nonzero parameter differences are units. Thus any two $Z$ values are independent uniform conditional on the original entries. Use independent labels for different applications.

\subsection{Proof of the batch lemma}

We now combine the flow of Section~\ref{sec:flow} with the identity of Section~\ref{sec:path}. Use the same lengths, prime list and modulus $Q$ as before. The constants in the circuit sizes may depend on $J$.

\step{Reduction to local sums}
Use three bit shares per Boolean wire as in Section~\ref{sec:equations} and distribute the predicates among the primes. With five distinct positions, checking a predicate needs only modular sums of local functions. For completeness, express it by arithmetic gates over the field, with bit inputs. Represent each arithmetic wire of value $w$ by the evaluations of $w+\alpha X+\beta X^2$ at $1,\ldots,5$, one evaluation at each position. In the planting $\alpha,\beta$ are independent uniform, freshly chosen on each wire. Any two evaluations are independent uniform even conditional on $w$, by the nonzero two-by-two determinant. Membership in the space of quadratic evaluations is checked by linear equations. Recover the constant term linearly, comparing it to the given local bit at an input and to the required value at the output. Constants and additions are checked linearly. For a multiplication gate let $f,g$ be the polynomials on its input wires and $u$ the polynomial on the output wire. Impose the equation
\[
 \sum_{i=1}^5\lambda_i\big(f(i)g(i)-u(i)\big)=0,\qquad
 \lambda_i=\prod_{\substack{1\le j\le5\\ j\ne i}}\frac{-j}{i-j}.
\]
Each summand is local to position $i$. Since $fg-u$ has degree at most four, the left side equals $f(0)g(0)-u(0)$ by interpolation. This is the five-point version of the argument in~\cite{BGW,Wang,OD}.

Combine the sums by the Chinese remainder theorem. The count per prime is at most $d$ for all sufficiently large $k$, as in Section~\ref{sec:equations}. Apply Lemma~\ref{lem:flow} independently to each resulting sum.

\step{The two families of equations}
For each $e$ we now have a list of triple sums in \eqref{eq:flow2}. Pad to length $d$ and apply the linear map of Section~\ref{sec:equations} of length $4d$ and distance at least $d$, applying the same map to the copies of the third entry. For an encoded triple $x_a,x_b,x_c$, introduce masks $z_a,z_b,z_c$ chosen uniformly with zero sum in the planting. Here $c=c_1$. Put a copy of $z_c$ at every other $c_j$. All stored masks have independent uniform reference laws. In the planting every edge sees its reference law. This follows from Lemma~\ref{lem:chain}, since an edge can see neither two copies of one mask nor all three masks.

In a separate family impose equality modulo $Q$ between consecutive copies, including the originals, of the third incidence variables before encoding and of the masks after encoding. Each equality is a two-term sum on strong nonneighbors by Lemma~\ref{lem:chain}. For each fixed pair and type of equality, split the list into arrays of length $d$, padding as needed, and apply the same distance map. Mask the encoded pairs by fresh uniform residues of zero sum in the planting. No edge sees both masks of a pair.

For either family take the two lists $y_i=[x_i+z_i]_Q$ and $y_i=z_i$ for each encoded sum, with the signs of the pair equations already included in the $x_i$. For a triple, each further occurrence of the third entry uses the corresponding local copies to compute these lists.

\step{Energies}
For a list on a pair or triple $T$, take
\begin{equation}\label{eq:form}
 2\left(\sum_{i\in T}y_i\right)^2+\sum_{\{i,j\}} V_{ij} .
\end{equation}
For a pair use its one correction. For a triple the first square uses $c=c_1$. In its expansion replace $c_1$ by $c_s$ only in the mixed product with $b$, so that the three mixed products use $ab,ac_1,bc_s$. Include a correction for each of these that is a nonedge. In \eqref{eq:path} use the actual entries of this last pair. Provided the copies agree, the mixed products on nonedges cancel exactly. Thus the entire expression is a sum of vertex and edge functions. For a two-term equation this identity has no prerequisite.

By \eqref{eq:variance}, after multiplying by a fixed positive integer, \eqref{eq:form} is a sum of squares of integer linear forms $U$ in local entries. Clear the denominators in the forms first and then multiply the expression so that every positive weight is an integer, repeating the forms accordingly. These include the original sum. All constants depend only on $J$ and the primes can avoid their nonzero factors. On a passing input all the forms can be made zero modulo $Q$ by the planting just described.

For each $U$ use $(U-QS_U)^2$ with a bounded integer $S_U$ specified by bit shares. The range is fixed since $|U|=O_J(Q)$. Set $S_U=U/Q$ in the planting. Sum these squares separately for the family of pair equations and for the family of triple equations. A sum below $d$ for the pairs forces all copies to agree, by distance and the two lists. In particular the unencoded entries agree, as do the copies of their masks. The common linear encoding and the use of canonical residues now give equality on both masked lists. Then a sum below $d$ for the triples forces every triple equation, so that \eqref{eq:flow} and \eqref{eq:flow2} imply all the original sums.

\step{Completing the batch}
In each energy the sum of the terms $U^2$ uses the vertex and edge functions just obtained. Their means in the planting are fixed. Each list separately has uniform entries with product law on real edges, and the path symbols have fixed pair laws conditional on the entries. Group terms separately for the two lists, the fixed pairs or triples, the path types and the edges, so that choices across coordinates are independent conditional on the inputs to the masks. A nonedge in a pair test uses dependent masks, but after cancellation no term requires the joint distribution at that nonedge. Every term at a coordinate has absolute value $O_J(Q^2)$ before the sign splittings.

The remaining terms are scalars and bounded coefficients times $Q$ times single local entries. At each vertex fix three distinct incident edges and assign $A,B,C$ in that order. Split each coefficient of a local entry using only these three edges. The last two know the larger exponent, so they read the exceptional entries. The circuit checks that the prefix lists for $B,C$ agree and contain that for $A$. At these addresses it reads the corresponding local entry, including a path symbol when needed. Each edge uses only its own exceptional symbols to compute its contribution. Keep a separate array for each type of term being read. The prefix, truncation and circuit arguments in Sections~\ref{sec:local}--\ref{sec:proof} apply with trees of depth one and $O_J(1)$ arrays per layer. The circuit checks all ranges, all splittings and both scalar totals. The comparing circuit for the exceptional terms needs only entries read directly. The variance and decoding bounds of Section~\ref{sec:proof} give a failure probability and a logarithmic cost before the readings of $O_J(1/k)$ each.

To verify the implication in Lemma~\ref{lem:batch}(ii), work backwards through the layers. At a given layer \eqref{eq:energy} holds for the pair equations without any assumption about the copies. Hence \eqref{eq:small} and \eqref{eq:target} bound the first energy by $4\Delta<d$. This proves agreement of all copies. We may now use \eqref{eq:energy} for the triple equations. The same two bounds give a second energy of at most $4\Delta<d$. Thus all the local sums vanish modulo $Q$, so the circuit at the start of the layer accepts.

Use the two-interval construction for position 4 in Lemma~\ref{lem:read} independently at each vertex. Each reader pays $1+O(1/k)$ bits of logarithmic cost. Rotate the ordered triple of edges at each vertex through a cyclic ordering of its incident edges between batches. Over a common period the average cost on an edge $uv$, apart from the summable errors, is
\[
 \frac{2}{\deg_J(u)}+\frac{2}{\deg_J(v)}\le\frac43 .
\]
For each step of this fixed period, let $r_e$ count the endpoints at which $e$ has role $B$ or $C$. These vectors are independent of $k$ and give the required list. This proves Lemma~\ref{lem:batch}. Together with the iteration in Section~\ref{sec:iteration}, this completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\begin{samepage}
\paragraph{Declaration of AI use.}
The authors' contribution was limited to proposing the research direction and posing the questions. AI tools developed the proofs and wrote the entire manuscript. The authors have so far undertaken very little independent checking of the arguments and hope to study the proofs and the underlying mathematical ideas in the coming months.

Theorems~\ref{thm:upper} and~\ref{thm:main}, Proposition~\ref{prop:boxes} and all eleven lemmas, including Lemma~\ref{lem:batch}, have been formally verified in Lean~4.34.1. The Lean sources and verification records accompany this paper.
\end{samepage}


\begin{thebibliography}{99}
\bibitem{Alon}
N.~Alon, Testing subgraphs in large graphs,
\emph{Random Structures Algorithms} \textbf{21} (2002), 359--370.
\href{https://doi.org/10.1002/rsa.10056}{doi:10.1002/rsa.10056}.

\bibitem{ADLRY}
N.~Alon, R.~A. Duke, H.~Lefmann, V.~R\"odl and R.~Yuster, The algorithmic aspects of the regularity lemma,
\emph{J. Algorithms} \textbf{16} (1994), 80--109.
\href{https://doi.org/10.1006/jagm.1994.1005}{doi:10.1006/jagm.1994.1005}.

\bibitem{AFKS}
N.~Alon, E.~Fischer, M.~Krivelevich and M.~Szegedy, Efficient testing of large graphs,
\emph{Combinatorica} \textbf{20} (2000), 451--476.
\href{https://doi.org/10.1007/s004930070001}{doi:10.1007/s004930070001}.

\bibitem{Batcher}
K.~E. Batcher, Sorting networks and their applications,
in \emph{AFIPS Spring Joint Computer Conference}, 1968, 307--314.
\href{https://doi.org/10.1145/1468075.1468121}{doi:10.1145/1468075.1468121}.

\bibitem{Behrend}
F.~A. Behrend, On sets of integers which contain no three terms in arithmetical progression,
\emph{Proc. Natl. Acad. Sci. USA} \textbf{32} (1946), 331--332.
\href{https://doi.org/10.1073/pnas.32.12.331}{doi:10.1073/pnas.32.12.331}.

\bibitem{BGW}
M.~Ben-Or, S.~Goldwasser and A.~Wigderson, Completeness theorems for non-cryptographic fault-tolerant distributed computation, in \emph{Proceedings of the 20th Annual ACM Symposium on Theory of Computing}, 1988, 1--10.
\href{https://doi.org/10.1145/62212.62213}{doi:10.1145/62212.62213}.

\bibitem{BES}
W.~G. Brown, P.~Erd\H{o}s and V.~T. S\'os, \href{https://www.renyi.hu/~p_erdos/1973-25.pdf}{Some extremal problems on $r$-graphs},
in \emph{New Directions in the Theory of Graphs}, Academic Press, New York, 1973, 53--63.

\bibitem{CFreg}
D.~Conlon and J.~Fox, Bounds for graph regularity and removal lemmas,
\emph{Geom. Funct. Anal.} \textbf{22} (2012), 1191--1256.
\href{https://doi.org/10.1007/s00039-012-0171-x}{doi:10.1007/s00039-012-0171-x}.

\bibitem{CFsurvey}
D.~Conlon and J.~Fox, Graph removal lemmas,
in \emph{Surveys in Combinatorics 2013}, London Math. Soc. Lecture Note Ser. \textbf{409}, Cambridge Univ. Press, Cambridge, 2013, 1--50.
\href{https://doi.org/10.1017/CBO9781139506748.002}{doi:10.1017/CBO9781139506748.002}.

\bibitem{CGLS}
D.~Conlon, L.~Gishboliner, Y.~Levanzov and A.~Shapira, A new bound for the Brown--Erd\H{o}s--S\'os problem,
\emph{J. Combin. Theory Ser. B} \textbf{158} (2023), 1--35.
\href{https://doi.org/10.1016/j.jctb.2022.08.005}{doi:10.1016/j.jctb.2022.08.005}.

\bibitem{Csaba}
B.~Csaba, Regular decomposition of the edge set of graphs with applications,
\href{https://arxiv.org/abs/2109.12394}{arXiv:2109.12394}, 2021.

\bibitem{EFR}
P.~Erd\H{o}s, P.~Frankl and V.~R\"odl, The asymptotic number of graphs not containing a fixed subgraph and a problem for hypergraphs having no exponent,
\emph{Graphs Combin.} \textbf{2} (1986), 113--121.
\href{https://doi.org/10.1007/BF01788085}{doi:10.1007/BF01788085}.

\bibitem{Fox}
J.~Fox, A new proof of the graph removal lemma,
\emph{Ann. of Math.} (2) \textbf{174} (2011), 561--579.
\href{https://doi.org/10.4007/annals.2011.174.1.17}{doi:10.4007/annals.2011.174.1.17}.

\bibitem{FHS}
J.~Fox, H.~Huang and B.~Sudakov, On graphs decomposable into induced matchings of linear sizes,
\emph{Bull. Lond. Math. Soc.} \textbf{49} (2017), 45--57.
\href{https://doi.org/10.1112/blms.12005}{doi:10.1112/blms.12005}.

\bibitem{FL}
J.~Fox and L.~M. Lov\'asz, A tight lower bound for Szemer\'edi's regularity lemma,
\emph{Combinatorica} \textbf{37} (2017), 911--951.
\href{https://doi.org/10.1007/s00493-016-3274-4}{doi:10.1007/s00493-016-3274-4}.

\bibitem{FW}
J.~Fox and Y.~Wigderson, Minimum degree and the graph removal lemma,
\emph{J. Graph Theory} \textbf{102} (2023), 648--665.
\href{https://doi.org/10.1002/jgt.22891}{doi:10.1002/jgt.22891}.

\bibitem{Furedi}
Z.~F\"uredi, Extremal hypergraphs and combinatorial geometry,
in \emph{Proceedings of the International Congress of Mathematicians} (Z\"urich, 1994), Birkh\"auser, Basel, 1995, 1343--1352.
\href{https://doi.org/10.1007/978-3-0348-9078-6_129}{doi:10.1007/978-3-0348-9078-6\_129}.

\bibitem{GHIM}
A.~Gir\~ao, E.~Hurley, F.~Illingworth and L.~Michel, Abundance: asymmetric graph removal lemmas and integer solutions to linear equations,
\emph{J. Lond. Math. Soc. (2)} \textbf{110} (2024), e70015.
\href{https://doi.org/10.1112/jlms.70015}{doi:10.1112/jlms.70015}.

\bibitem{GJS}
L.~Gishboliner, Z.~Jin and B.~Sudakov, The minimum degree removal lemma thresholds,
\emph{J. Combin. Theory Ser. B} \textbf{166} (2024), 203--221.
\href{https://doi.org/10.1016/j.jctb.2024.01.003}{doi:10.1016/j.jctb.2024.01.003}.

\bibitem{GS}
L.~Gishboliner and A.~Shapira, Efficient removal without efficient regularity,
\emph{Combinatorica} \textbf{39} (2019), 639--658.
\href{https://doi.org/10.1007/s00493-018-3899-6}{doi:10.1007/s00493-018-3899-6}.

\bibitem{GSW}
L.~Gishboliner, A.~Shapira and Y.~Wigderson, An efficient asymmetric removal lemma and its limitations,
\emph{Forum Math. Sigma} \textbf{13} (2025), e38.
\href{https://doi.org/10.1017/fms.2024.68}{doi:10.1017/fms.2024.68}.

\bibitem{Gowers}
W.~T. Gowers, Lower bounds of tower type for Szemer\'edi's uniformity lemma,
\emph{Geom. Funct. Anal.} \textbf{7} (1997), 322--337.
\href{https://doi.org/10.1007/PL00001621}{doi:10.1007/PL00001621}.

\bibitem{Green}
B.~Green, Lower bounds for corner-free sets,
\emph{New Zealand J. Math.} \textbf{51} (2021), 1--2.
\href{https://doi.org/10.53733/86}{doi:10.53733/86}.

\bibitem{HZ}
J.~Hou and H.~Zhao, A direct proof of the hypergraph removal lemma,
\href{https://hexagonmath.org/pdf/2612.13153v1}{Hexagon 2612.13153v1}, 2026.

\bibitem{Hunter}
Z.~Hunter, An improved construction for the triangle removal lemma,
\href{https://arxiv.org/abs/2507.05231}{arXiv:2507.05231}, 2025.

\bibitem{JXLX}
J.~Jin, Z.~Xiao, X.~Li and Z.~Xiao, Ruzsa--Szemer\'edi graphs at the quarter threshold,
\href{https://arxiv.org/abs/2612.34390}{arXiv:2612.34390}, 2026.

\bibitem{LFZ}
Y.~Lu, A.~Fan and J.~Zhou, A polynomial removal lemma for induced four-cycles,
\href{https://arxiv.org/abs/2612.32144}{arXiv:2612.32144}, 2026.

\bibitem{MX}
J.~Ma and S.~Xie, An improved bound for the triangle removal lemma,
\href{https://hexagonmath.org/pdf/2612.12449v1}{Hexagon 2612.12449v1}, 2026.

\bibitem{Noel}
J.~A. Noel, Obstructions to abundance and monochromatic gluing,
\href{https://hexagonmath.org/pdf/2612.02520v1}{Hexagon 2612.02520v1}, 2026.

\bibitem{OD}
C.~O'Dowd, Fox's bound can be tight for graph removal,
\href{https://hexagonmath.org/pdf/2612.12730v1}{Hexagon 2612.12730v1}, 2026.

\bibitem{Arithmetic}
OpenAI, Arithmetic tensor geometry, manuscript dated 9 December 2026.
\href{https://mathcommunity.github.io/oai-math-revised/papers/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{December release},
\href{https://github.com/openai/math/tree/main/lean/OAI/NumberTheory/Transcendence}{Lean sources}.

\bibitem{RS}
I.~Z. Ruzsa and E.~Szemer\'edi, Triple systems with no six points carrying three triangles,
in \emph{Combinatorics}, Vol.~II (Keszthely, 1976), Colloq. Math. Soc. J\'anos Bolyai \textbf{18}, North-Holland, Amsterdam, 1978, 939--945.

\bibitem{Sz}
E.~Szemer\'edi, Regular partitions of graphs,
in \emph{Problèmes combinatoires et th\'eorie des graphes} (Orsay, 1976), Colloq. Internat. CNRS \textbf{260}, CNRS, Paris, 1978, 399--401.

\bibitem{Wang}
X.~Wang, Linear tower height in the induced removal lemma,
\href{https://hexagonmath.org/pdf/2612.11287v1}{Hexagon 2612.11287v1}, 2026.
\end{thebibliography}
\end{document}